%% file: paper.tex
\documentclass[11pt]{article}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[letterpaper,left=1.04in,right=1.04in,top=.87in,bottom=.90in]{geometry}
\usepackage{tikz,caption,placeins,flafter}
\definecolor{ink}{HTML}{223540}
\definecolor{teal}{HTML}{176A73}
\definecolor{rust}{HTML}{993F29}
\definecolor{back}{HTML}{E4EFF0}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Four-site rigidity of generic qubit Gibbs states},pdfauthor={Mark Gladden - Astra models}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}
\newcommand{\tr}{\operatorname{tr}}\newcommand{\ad}{\operatorname{ad}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\id}{\mathrm{id}}\newcommand{\im}{\operatorname{im}}
\newcommand{\ket}[1]{|#1\rangle}\newcommand{\bra}[1]{\langle #1|}
\newcommand{\ev}{\mathcal E}\newcommand{\Co}{\mathcal C}
\newcommand{\NN}{\mathcal H_{\rm nn}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hm}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\title{\vspace*{-2.5em}Four-site rigidity of generic qubit Gibbs states}
\author{Mark Gladden - Astra models\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}\maketitle
\begin{abstract}
Can noise on overlapping four-site windows preserve the exact Gibbs state of a nearest-neighbor qubit chain? Fix a positive inverse temperature and an open-chain length of at least 110. For generic Hamiltonians the only sum of Hermiticity-preserving, trace-annihilating maps on these windows that kills the Gibbs state is a real multiple of the Hamiltonian commutator. If a Lindblad generator preserves this Gibbs state and its jumps and Hamiltonian terms each have this range, every jump is scalar. Neither detailed balance nor separate stationarity on each window is required. The proof uses integer Hamiltonians on 11 and 12 sites. A modular rank certificate and an irreducible characteristic polynomial determine the entire complex space of four-site operator sums preserving each eigenline of either seed. Growth of a boundary commutator detects the relative block commutators after a weak link is added between suitably scaled blocks. Each explicit seed is rigid simultaneously at every positive algebraic inverse temperature. For longer chains the fixed-temperature generic result gives no bound on approximate stationarity.
\end{abstract}

\section{A stationarity question}
For a diagonal nearest-neighbor Ising Hamiltonian, a local $Z$-dephasing
jump preserves the Gibbs state at every temperature. When the local
interactions do not commute, even ruling out each individual noise term
does not rule out a sum that preserves the state. A four-site window may
include three bonds, and the terms on successive windows may share all but
one site. Is the extra freedom sufficient to sustain dissipation while
preserving a generic equilibrium state exactly?

We answer this question for open chains. The size bound is sufficient,
not sharp. Let $\NN(N)$ be the real vector space parametrized by arbitrary
one-site Hermitian Pauli fields and arbitrary nearest-neighbor two-site
Hermitian Pauli couplings. Ignore an additive scalar. Write
$\rho_{\beta,H}=e^{-\beta H}/\tr(e^{-\beta H})$ and
$\Co_H=-i[H,\cdot]$. On any interval $J$ of at most $R$ consecutive sites
take any complex-linear map $T_J$ on matrices that preserves Hermiticity
and satisfies $\tr T_J(X)=0$ for all $X$. Embed it as
$T_J\otimes\id_{J^c}$. Their real span is $V_R(N)$. Locality here is
interval length, not the number of nonidentity letters irrespective of
separation. Evaluation is the real linear map
$\ev_P:L\mapsto L(P)$ into the traceless Hermitian operators.
\begin{theorem}[Four-site stationarity]\label{th:main}
Fix $\beta>0$ and $N=11u+12v$ with nonnegative integers $u,v$ and
$u+v>0$. Off a proper real-analytic zero set of Lebesgue measure zero in
$\NN(N)$,
\begin{equation}\label{eq:kernel}
             \ker(\ev_{\rho_{\beta,H}}:V_4(N)\longrightarrow
             \mathrm{Herm}_0)=\R\Co_H .
\end{equation}
In particular this holds at every fixed $N\ge110$. If a
Gorini--Kossakowski--Sudarshan--Lindblad (GKSL) generator $L$ satisfies
$L(\rho_{\beta,H})=0$, its centered noise vanishes whenever each jump and
each term in its Hamiltonian is supported on an interval of at most four sites.
\end{theorem}
This is a statement about the sum as a superoperator. It does not assert
that each signed term of an arbitrary representation vanishes. For a positive
noise decomposition we can recover the stronger individual conclusion
because its canonical noise matrix is a sum of positive matrices. A multiple
of $\Co_H$ cannot attract every state to a unique thermal state.

\begin{theorem}[Algebraic temperatures]\label{th:temp}
The two integer Hamiltonians in Table~\ref{tab:seeds} satisfy
\eqref{eq:kernel} at every positive algebraic $\beta$, simultaneously for
each Hamiltonian. For each positive length in the same semigroup there is
a rational-coefficient nearest-neighbor Hamiltonian with that property.
For these fixed witnesses any exceptional positive real temperatures form
a finite, possibly empty set of transcendental numbers.
\end{theorem}
Genericity in Theorem~\ref{th:main} concerns the full parameter
space, not a symmetry class, and fixes both $N$ and $\beta$. Theorem~\ref{th:temp}
fixes special Hamiltonians and varies $\beta$. Neither proves a uniform
lower bound on a nonzero singular value or excludes all positive real
exceptional temperatures for a fixed witness.

\paragraph{Relation to existing results.}
For open chains, pair rigidity holds for $N\ge5$ \cite{pair}, and
consecutive-triple rigidity for $N\ge72$ \cite{star}. The latter also
treats arbitrary-distance pairs, which neither contain nor are contained
in four-site windows as support classes. The four-spin tests in
\cite{pair} concern positive \emph{pair} noise; its Appendix~D,
Eqs.~(43)--(45), leaves the higher-range window and halo ranks conditional.
Lemma~\ref{l:parent} uses the odd-cycle transfer from complex parent
uniqueness to signed sparse-GKS rigidity already proved in
\cite[Lemma~3.2]{star}. For six- and seven-site pair seeds,
\cite[Appendix~B.1]{star} already transported orbit minors from a simple
modular eigenline to every eigenline using an adjugate column and an
irreducible characteristic polynomial. Here the ranks certify four-site
operator sums on eleven- and twelve-site seeds.

Chiba \cite[Sec.~V, Theorems~2--3 (OBC)]{chiba} proves that, for the open
mixed-field Ising chain with nonzero coupling and both fields nonzero,
only linear combinations of the identity and Hamiltonian commute with
the Hamiltonian among operator sums of range at most $N/2$. This includes
range four for $N\ge8$; preserving one eigenline is a different condition.
For finite-dimensional unital trace-preserving channels,
\cite[Theorem~3.5(a)]{agg} identifies the fixed points with the commutant
of the operation elements. Unitality is not assumed here.

Carlen, Huse and Lebowitz \cite{chl} and Aguilar \cite{aguilar} treat a
single supported bath. With the target Hamiltonian as drift and
$d_A\le d_B$, maximal operator Schmidt rank of the Gibbs state forces the
bath dissipator on $A$ to vanish \cite[Theorem~2, Appendix~A.3]{aguilar}.
The Schmidt-span constraint of \cite[Lemma~3, Corollary~1]{jtv} assumes an
individually stationary local term; the stabilizer examples of \cite{guo}
use special Hamiltonians. Here only the sum must annihilate the Gibbs state.

Inverse-generator methods \cite[Sec.~II, Eqs.~(2)--(6)]{bairey},
\cite{reverse} formulate the stationarity equations, not their rank on
this Gibbs family. Qi and Ranard \cite[Secs.~2.2--2.3]{qi} use Hermitian
covariance reconstruction (see also \cite{zhu}); Xie, Xue and Zhang
\cite[Sec.~II.B, Eqs.~(8)--(12)]{xie} give the complex nullspace test
for a single right eigenline. The test does not supply the seed ranks.

\paragraph{Proof strategy.}
Section~\ref{sec:parent} turns a one-vector test into a statement about
every signed map on a ground projector. Section~\ref{sec:seed} certifies
this test on two blocks without finding their ground energies. At a product
of blocks there is one independent stationary commutator per block.
Section~\ref{sec:glue} proves that a weak nearest-neighbor coupling removes
all relative commutators. Sections~\ref{sec:gibbs} and~\ref{sec:temp}
pass to positive temperature; only the second passage uses arithmetic.

\section{From a complex parent to signed local maps}\label{sec:parent}
Use the usual Hermitian Pauli matrices $I,X,Y,Z$ with $Y_{12}=-i$.
List all distinct nonidentity Pauli words of interval length at most $R$
as $F_a$, and denote their complex linear span by $S_R$. An element of
$S_R$ is a sum of interval terms; its total support need not fit one window. For $N\ge R$ their
number is
\begin{equation}
 m=3N+9\sum_{\ell=2}^{R}(N-\ell+1)4^{\ell-2}.
\end{equation}
The two end letters of a minimal interval are nonidentity. Call $a,b$
compatible if the union of their supports fits in an allowed interval.

Every $L\in V_R$ has a unique expression
\begin{equation}\label{eq:canon}
 L(D)=-i[G,D]+\sum_{a,b} C_{ab}
       \left(F_aD F_b-\tfrac12\{F_b F_a,D\}\right),
\end{equation}
where $G\in S_R$ is Hermitian, $C=C^*$, and $C_{ab}=0$ for incompatible
pairs. To see the representation on an interval, expand the Hermitian
Choi matrix in the vectorized orthogonal Pauli basis including the identity.
Its block perpendicular to the identity on both axes specifies $C$, with
the common basis normalization accounted for. Subtract the displayed
dissipative part. The remaining Hermiticity-preserving map has the form
$D\mapsto A D+D A^*$, because its Choi matrix has only the identity row
and column. Its trace vanishes for every $D$, so $A+A^*=0$, leaving a
commutator with unique traceless Hermitian $G$. Embedding and summing gives
\eqref{eq:canon}, and the same Choi argument gives global uniqueness.
Conversely a real diagonal entry or paired Hermitian off-diagonal entry
of $C$ can be assigned to an interval containing its supports. This uses no
positive decomposition of a sparse positive matrix. Counting local maps
by minimal spanning interval gives
\begin{equation}\label{dim}
 D_R=\dim_{\R} V_R=(N-R+1)(16^R-4^R)-(N-R)(16^{R-1}-4^{R-1}).
\end{equation}
Indeed a full interval of length $k$ has $4^k(4^k-1)$ real
trace-annihilating parameters, and each newly added length-$R$ window
duplicates only the coordinates in its overlap with the previous window.

Let $H=\sum_a h_a F_a$ be nonconstant, $\psi$ a normalized eigenvector,
$P=\ket\psi\bra\psi$, $Q=I-P$, and let $U$ have columns $QF_a\psi$.
The hypothesis
\begin{equation}\label{eq:parent}
                   \ker_{\C} U=\C h
\end{equation}
means that the complex operators in $\C I+S_R$ that send $\psi$ to
its own line are precisely $\C I+\C H$. Complex coefficients matter: $|0\rangle$ is killed by $X+iY$, which is not Hermitian.

\begin{lemma}[Support eliminates indefinite covariance]\label{l:parent}
Suppose \eqref{eq:parent} holds. On the active indices
$\{a:h_a\ne0\}$ join incompatible pairs. Suppose this graph is connected
and contains an odd cycle, and every inactive index has an active
incompatible neighbor. Then $\ker\ev_P=\R\Co_H$ on $V_R$.
\end{lemma}
\begin{proof}
If $L(P)=0$, the $Q,Q$ block of \eqref{eq:canon} gives $UCU^*=0$.
Since $U$ is injective on $h^\perp$, the compression of $C$ to $h^\perp$
vanishes. In the splitting $\C h\oplus h^\perp$ its remaining diagonal
scalar and off-diagonal vector therefore have the form
$C=hv^*+vh^*$ with $v\in\C^m$. For an inactive $a$ and its incompatible
active neighbor $b$, $0=C_{ab}=v_a h_b$ since $h$ is real. Thus $v_a=0$.
For active indices put $z_a=v_a/h_a$. At every edge,
$z_a=-\overline{z_b}$. The imaginary part is constant, and the real part
changes sign along edges. An odd cycle makes the real part zero there and
connectedness propagates zero everywhere. Hence $v=ic h$, $c\in\R$,
and $C=0$. The remaining $G$ preserves the eigenline and has real Pauli
coefficients, so $G$ is a real multiple of $H$. Conversely $\Co_H(P)=0$.
\end{proof}

Three one-site field coefficients suffice for the graph hypothesis.
At sites $1,R+1,2R+1$ take a nonzero one-site coefficient on each. They
form a forbidden triangle. Any site of a nonidentity word is at least $R$
bonds from the first or the last anchor, so this word has an edge to the
triangle whenever the word is active, or an incompatible active index
otherwise. The seeds below have nonzero $X$ coefficients at sites $1,5,9$ (Figure~\ref{fig:anchors}).

\begin{figure}[htbp]\centering
\input{figures/anchors}
\caption{Three forbidden pairs for a four-site window. Any two filled sites
are separated by at least four bonds, so no interval of four sites
contains both. The right panel shows incompatibility, not Hamiltonian
couplings. Only the beginning of each seed chain is drawn.}
\label{fig:anchors}
\end{figure}

\section{Two exact open-chain seeds}\label{sec:seed}
We state the eigenstate certificate separately. It avoids deciding which
among $2^n$ real eigenvalues is the smallest. Let
$B_a=i^{-y_a}F_a$, where $y_a$ is the number of $Y$ letters in the word.
These are real signed permutation matrices, including the antisymmetric
ones. They span the same complex space as the $F_a$. Both witnesses $H$
have integer entries and $H=\sum h'_a B_a$ with $h'_a\in\mathbb Z$.
Choose $j$ with $h'_j\ne0$ and form an $m$-column matrix
\[
   W_j(v)=[v,B_1v,\ldots,B_{j-1}v,B_{j+1}v,\ldots,B_m v].
\]
\begin{lemma}[One modular eigenline suffices]\label{l:adj}
Suppose $f(t)=\det(tI-H)$ is irreducible over $\mathbb Q$.
Modulo a prime $p$ let $e$ be a simple root of $f$, let $v_p$ span its
eigenline, and suppose $h'_j\ne0\bmod p$. If a specified $m$-row
minor of $W_j(v_p)$ is nonzero modulo $p$, then every complex eigenvector
of $H$ satisfies \eqref{eq:parent} in the Hermitian Pauli basis.
\end{lemma}
\begin{proof}
The matrix $\operatorname{adj}(tI-H)$ has polynomial entries over
$\mathbb Z$. At $e$ its image is exactly the eigenline: the simple root
makes $eI-H$ of corank one, with a nonzero cofactor. Choose a column
$a(t)$ that specializes to a nonzero multiple of $v_p$. The corresponding
specified minor $g(t)$ of $W_j(a(t))$ satisfies $g(e)\ne0\bmod p$.
If $g$ vanished at one complex root of $f$, the irreducible monic
polynomial $f$ would divide $g$ in $\mathbb Q[t]$, hence in
$\mathbb Z[t]$ by monic division. This contradicts the modular value.
At every complex root $\lambda$, $a(\lambda)$ is therefore nonzero, and
is an eigenvector by the adjugate identity. The irreducible characteristic
polynomial in characteristic zero has simple roots. This treats all
eigenvectors, since rescaling does not change rank. The deleted column is
a combination of the others and $v$ by $Hv=\lambda v$. Consequently
$[v,B_1v,\ldots,B_m v]$ has rank $m$ and its sole relation is
$(-\lambda,h')$. Returning from $B_a$ to $F_a$ proves the claim.
\end{proof}

\paragraph{Integer coefficients.}
Table~\ref{tab:seeds} specifies both Hamiltonians in the \emph{physical}
Pauli basis. A bond coefficient in row $i$ multiplies the indicated letters
at $i,i+1$. For instance $XZ$ denotes $X_iZ_{i+1}$, not their symmetrization.
All unlisted coefficients vanish. The allowed parent space is still the
entire complex four-site space, not this real-symmetric ansatz for $H$.

\begin{table}[htbp]\centering\small\setlength{\tabcolsep}{3.1pt}
\caption{Two integer Hamiltonians. A dash denotes an absent site or bond.
Each group lists two fields followed by five bonds in the physical Pauli basis.}
\label{tab:seeds}
\begin{tabular}{r@{\quad}rrrrrrr@{\qquad}rrrrrrr}
\toprule & \multicolumn{7}{c}{$n=11$}&\multicolumn{7}{c}{$n=12$}\\
\cmidrule(lr){2-8}\cmidrule(lr){9-15}
$i$ & $X$ & $Z$ & $XX$ & $XZ$ & $ZX$ & $ZZ$ & $YY$ &
$X$ & $Z$ & $XX$ & $XZ$ & $ZX$ & $ZZ$ & $YY$\\\midrule
1 & $2$ & $-5$ & $4$ & $3$ & $-8$ & $-4$ & $7$ & $9$ & $-7$ & $2$ & $7$ & $-9$ & $-5$ & $8$\\
2 & $2$ & $8$ & $-8$ & $-5$ & $-5$ & $-2$ & $8$ & $-2$ & $6$ & $-4$ & $2$ & $-7$ & $-4$ & $5$\\
3 & $-5$ & $8$ & $-6$ & $-4$ & $8$ & $-8$ & $-5$ & $-7$ & $-1$ & $2$ & $-2$ & $-4$ & $-8$ & $-4$\\
4 & $4$ & $2$ & $5$ & $-3$ & $-6$ & $-1$ & $-9$ & $-2$ & $1$ & $9$ & $-5$ & $-7$ & $3$ & $-1$\\
5 & $-1$ & $7$ & $5$ & $-7$ & $3$ & $7$ & $-4$ & $-7$ & $-9$ & $-6$ & $4$ & $-6$ & $-2$ & $-5$\\
6 & $-6$ & $-5$ & $5$ & $-7$ & $-1$ & $8$ & $7$ & $-4$ & $5$ & $-4$ & $4$ & $7$ & $-9$ & $-1$\\
7 & $3$ & $5$ & $7$ & $2$ & $5$ & $2$ & $-8$ & $-1$ & $-9$ & $3$ & $-6$ & $-8$ & $7$ & $-8$\\
8 & $-7$ & $-9$ & $-3$ & $6$ & $6$ & $-9$ & $7$ & $-7$ & $1$ & $-1$ & $-6$ & $-9$ & $-2$ & $-6$\\
9 & $2$ & $-9$ & $2$ & $2$ & $-8$ & $-9$ & $2$ & $9$ & $-1$ & $5$ & $-3$ & $6$ & $2$ & $-2$\\
10 & $6$ & $-1$ & $-8$ & $5$ & $-9$ & $-5$ & $-4$ & $-3$ & $-2$ & $-1$ & $6$ & $4$ & $-5$ & $6$\\
11 & $8$ & $-1$ & -- & -- & -- & -- & -- & $-9$ & $9$ & $-7$ & $-5$ & $-5$ & $-3$ & $6$\\
12 & -- & -- & -- & -- & -- & -- & -- & $1$ & $-4$ & -- & -- & -- & -- & --\\
\bottomrule\end{tabular}\end{table}

\paragraph{What the computation certifies.}
Table~\ref{tab:cert} gives the two finite calculations. The accompanying
machine-readable certificates contain the polynomials, modular moments,
factorizations, modular eigenvector and row choices. Here is the exact
acceptance test; in particular, neither a floating-point eigenvector nor
a candidate factorization is an input accepted on faith.

\begin{table}[htbp]\centering\small
\caption{Exact certificate quantities. $d$ is the Hilbert dimension and
$m$ is the order of the tested parent minor. $D_4$ is the comparison
dimension of the \emph{unconstructed} space of local maps. The last two
columns are a root and a determinant in $\mathbb F_{1013}$.}
\label{tab:cert}
\begin{tabular}{rrrrrr}\toprule
$n$ & $d$ & $m$ & $D_4$ & $e$ & $\det W_j(v_p)[S,:]$\\\midrule
11 & 2048 & 1599 & 494016 & 507 & 746\\
12 & 4096 & 1791 & 555264 & 475 & 521\\\bottomrule
\end{tabular}\end{table}

\begin{enumerate}
\item For a listed prime $p$, form the signed-mask action of $H$ from its
coefficients. In a word $B$ put $\mathsf x=1$ on $X,Y$ letters and
$\mathsf z=1$ on $Y,Z$ letters, interpreting the bit strings with site
one most significant. Then
\[
 (Bv)_r=(-1)^{\operatorname{popcount}((r\mathbin{\rm xor}\mathsf{x})
  \mathbin{\rm and}\mathsf{z})}\,v_{r\mathbin{\rm xor}\mathsf x}.
\]
Compute $s_k=e_0^T H^k e_0$ for $0\le k<2d$ in $\mathbb F_p$. Compare the recomputed moments with the certificate. A scalar recurrence
proposes a monic $f_p$ of degree $d$. Check it against the retained
polynomial and recompute $f_p(H)e_0=0$ by Horner iteration.
Thus $f_p$ is a recurrence for \emph{all} scalar moments. Compute the
polynomial part $r_p(t)$ of $f_p(t)\sum_{k\ge0}s_k t^{-k-1}$, verify
the missing negative-power coefficients through the supplied moments,
and check $\gcd(r_p,f_p)=1$. The scalar generating function is $r_p/f_p$
in lowest terms; its denominator has degree $d$. The minimal polynomial
of $H\bmod p$ must be a multiple of that denominator, so by its degree
the characteristic polynomial is exactly $f_p$. This is the classical
scalar Krylov argument \cite{krylov}, not a probabilistic rank estimate.
\item Multiply the supplied monic factors, with their multiplicities,
and compare with $f_p$. For each factor $g$ of degree $k$ check
$t^{p^k}=t\bmod g$ and $\gcd(g,t^{p^{k/q}}-t)=1$ for every prime $q\mid k$.
These conditions say its irreducible factors have degree dividing $k$
and not dividing any proper divisor $k/q$, with no repetitions. Hence
$g$ is irreducible. A proper monic integer factor of $f$ of degree at
most $d/2$ would have, at every prime, a degree obtainable as a
subset sum of these degrees, with multiplicities \cite{abbott}.
For $n=11$, at $1009,1013,1019,1021$ the successive intersections contain
$572,30,1,0$ possible degrees. For $n=12$ the counts at $1009,1013,1019$
are $31,8,0$. Gauss's lemma excludes a proper rational factor in both
cases. Figure~\ref{fig:sieve} shows the actual degree sets behind these counts.
\item At $p=1013$ check $f_p(e)=0,\ f'_p(e)\ne0$ and
$Hv_p=e v_p,\ v_p\ne0$. Put $v_p$ first, then $B_av_p$ for all words
except $X_1$, ordered by increasing minimal interval length, then left
endpoint, then lexicographically with $I<X<Y<Z$. Use the eigenvector
and ordered, zero-based row list $S$ from the accompanying
\path{supplement/certificate_n11.json} or \path{supplement/certificate_n12.json}.
The resulting determinants modulo $1013$ are those in Table~\ref{tab:cert}.
\end{enumerate}

\begin{figure}[htbp]\centering
\input{figures/sieve}
\caption{Which proper factor degrees remain possible? Each stroke marks a
distinct integer degree from $1$ to $2^{n-1}$ attainable at every prime
through the one shown; dense runs can merge visually. The blank final
strip for each seed records an empty intersection, not missing data.
The row counts are exact.}
\label{fig:sieve}
\end{figure}

Irreducibility is needed to pass from a successful modular eigenline to
the ground state: a different rational factor could carry the ground
eigenvalue. The use of conjugate eigenvalues for nonvanishing is
classical; compare \cite{emmrich}. No generic Galois group for spin
Hamiltonians is assumed here. Lemmas~\ref{l:adj} and~\ref{l:parent} now
give $\ker\ev_P=\R\Co_H$ on either seed, in fact for \emph{every}
eigenprojector of rank one. The remaining problem is that a sum of block Hamiltonians
on a tensor-product chain leaves an independent commutator on
each block.

\FloatBarrier
\section{How a weak bond removes a relative commutator}\label{sec:glue}
We give the argument for $R\ge2$; only $R=4$ will be instantiated.
Each block has length at least $2R+1$, a nondegenerate ground
vector $\psi_j$, and satisfies \eqref{eq:parent} and the support graph
hypotheses of Lemma~\ref{l:parent}. Assume the three single-site anchors
described above or, more generally, the
graph hypotheses together with nonzero Hamiltonian support outside each
edge window of length $R$. For each outgoing edge take a Hermitian
one-site Pauli $X$ at the right end of the left block such that
$\ad_H^{R-1}(X)$ has a nonzero term on the $R$th site in from that end.
Use a nonconstant Pauli $Y_0$ on the left end of the next block.
The symbols $X,Y_0$ represent the two coupling factors; both may be
the Pauli $X$. Here $\ad_H(D)=[H,D]$, without the factor $-i$ in $\Co_H$.

\subsection{Exactly which maps vanish on a product?}
On an end collar $C$ of length $R-1$ write
$U_C=\{B_C\psi:B_C\in\operatorname{End}(\mathcal H_C)\}$, with identities
understood outside $C$. An operator on $C$ annihilating $\psi$ must by
\eqref{eq:parent} be $a(H-E I)$, where $E$ is the ground energy.
A nonzero Pauli coefficient outside $C$ forces $a=0$. Thus the map
$B_C\mapsto B_C\psi$ is injective. In Schmidt coordinates this says the
reduced density matrix on $C$ has full rank: otherwise a nonzero
projector onto its kernel annihilates $\psi$. In particular evaluation
of \emph{arbitrary superoperators} supported on $C$ is injective on
$P=\ket\psi\bra\psi$. Indeed in a Schmidt expansion
$\psi=\sum_i s_i\,\ket{i}\ket{i'}$ all $s_i>0$ and $i$ ranges over a
basis of $C$. From
\[
(T\otimes\id)(P)=\sum_{i,k}s_i s_k\,T(|i\rangle\langle k|)
                        \otimes |i'\rangle\langle k'|
\]
we read off every matrix $T(|i\rangle\langle k|)$. The same argument
applies to the \emph{union} of two end collars of independent blocks,
since their full-rank reduced states tensor.

\begin{lemma}[Product kernel]\label{l:product}
At the normalized product projector $P_0=\bigotimes_{j=1}^b P_j$,
$\ker\ev_{P_0}=\spn_{\R}\{\Co_{H_j}:1\le j\le b\}$ in $V_R$ of the
whole chain, with the block commutators extended by identity.
\end{lemma}
\begin{proof}
Split a stationary $L$ into internal sums $L_j$ and crossing sums $T_e$
on edges $e=(j,j+1)$; a length-$R$ window cannot meet three blocks.
For each endpoint, the reduction of $T_e$ obtained by putting the other
block in its state and tracing it out is a local trace-annihilating,
Hermiticity-preserving collar map $F_{e,j}$. For example, on the first
block it is $A\mapsto\tr_{j+1} T_e(A\otimes P_{j+1})$. In this formula $T_e$ acts by identity outside the two collars.
Tracing out the second block uses only its reduced collar state, so
$F_{e,j}$ acts by identity outside the first collar.
Taking the $j$th marginal in $L(P_0)=0$ shows
\[
 L_j+\sum_{e\ni j}F_{e,j}=c_j\Co_{H_j}
\]
as an equality of maps, by block rigidity. From each $T_e$ subtract
the two extended reductions and call the result $S_e$. On the two-block
product its output has both marginals zero: a reduction cancels its
own marginal, and the other has zero trace. The $c_j\Co_{H_j}$ kill
$P_0$, so $\sum_e S_e(P_0)=0$. Taking the marginal on the two endpoints
of $e$ kills all other residuals, including adjacent ones by the zero
marginals. Hence $S_e(P_j\otimes P_{j+1})=0$. Its support lies in the
union of the two collars. The injectivity above applies even though that
union can be longer than $R$, giving $S_e=0$ as a map. This proves
containment and the reverse inclusion is immediate.
\end{proof}

\subsection{A current that cannot be removed by a collar map}
Write $A=H_A-E_A I$ and $B=H_B-E_B I$ for consecutive blocks, and let
$C$ be the right collar of $A$. Repeatedly using $A\psi_A=0$ gives
\[
 A^k X\psi_A=\ad_{H_A}^k(X)\psi_A .
\]
The nested commutators reach at most $k+1$ sites, so these vectors lie
in $U_C$ for $k<R-1$. Define
\begin{equation}\label{eq:escape}
 r=(I-\Pi_{U_C})A^{R-1}X\psi_A .
\end{equation}
This vector is nonzero. Otherwise some $D_C$ obeys
$(\ad_{H_A}^{R-1}(X)-D_C)\psi_A=0$. The operator in parentheses has
range $R$ and must equal $a(H_A-E_AI)$. Its support is in the final
$R$ sites, so $a=0$. This contradicts the stipulated nonzero Pauli
coefficient outside $C$. Figure~\ref{fig:collar} illustrates the seed calculation.

\begin{figure}[htbp]\centering
\input{figures/escape}
\caption{Leaving the three-site collar. Sites $A_1$ and $B_1$ meet at
the weak link; subscripts count away from the link on each block. Below
the schematic, one actual term of $\ad_{H_A}^k(X_{A_1})$ at each depth
is shown with its signed coefficient for both seeds. Letters are
in the real basis $X^x Z^z$: $XZ$ is a product \emph{on one site}, not a
two-site bond. At depth three the marked fourth site is reached.}
\label{fig:collar}
\end{figure}

Consider $H_A+sH_B+tK$ with $K=X\otimes Y_0$, $s>0$, and suppress
identity factors. The ground vector at zero coupling is
$\psi_0=\psi_A\otimes\psi_B$. Since the left endpoint of $B$ has faithful
reduced state, $Y_0\psi_B$ is not a scalar multiple of $\psi_B$.
Choose a positive eigenvalue $\delta$ of $B$ with
$P_\delta Y_0\psi_B\ne0$, normalize $\eta=P_\delta Y_0\psi_B/
\|P_\delta Y_0\psi_B\|$, and put $d_0=\langle\eta,Y_0\psi_B\rangle>0$.
The derivative $x$ of the ground vector in the gauge
$\langle\psi_0,x\rangle=0$ solves
\[
 (A\otimes I+sI\otimes B)x=-(I-P_0)K\psi_0.
\]
This follows by differentiating the eigenvalue equation and projecting off
$\psi_0$; the left side is invertible on its orthogonal complement. Hence
\[
 (I\otimes\bra\eta)(A\otimes I)x
       =-d_0 A(A+s\delta I)^{-1}X\psi_A .
\]
Set
\begin{align*}
 O_A&=-i(\ket r\bra{\psi_A}-\ket{\psi_A}\bra r),&
 O_B&=\ket\eta\bra{\psi_B}+\ket{\psi_B}\bra\eta,\\
 q(D)&=\tr[(O_A\otimes O_B)D].
\end{align*}
The two observables are centered on the respective ground states.
An internal map has zero $q$-output on $P_0$ because it leaves the
other block unchanged. For a crossing map expand its two-sided actions
in simple products of operators on the collars. Its $A$-components
on $P_A$ are linear combinations of $\ket u\bra v$ with $u,v\in U_C$.
They are killed by $O_A$ under the trace, as $r\perp U_C$. Thus
$q$ kills the \emph{entire} evaluation image at $P_0$. Applying it to
$\Co_{H_A}\dot P$ for $\dot P=\ket x\bra{\psi_0}+\ket{\psi_0}\bra x$
instead gives
\begin{align}
 \mu(s)&=2\operatorname{Re}\langle r\otimes\eta,(A\otimes I)x\rangle
       =-2d_0\operatorname{Re}\langle r,A(A+s\delta I)^{-1}X\psi_A\rangle
       \notag\\
 &=-2d_0(-1)^{R-2}\|r\|^2 (s\delta)^{-(R-1)}+O(s^{-R}).
 \label{eq:asym}
\end{align}
For the last line expand the resolvent for $s\delta>\|A\|$.
The coefficients through $A^{R-2}$ vanish by the collar observation,
and $\langle r,A^{R-1}X\psi_A\rangle=\|r\|^2$ by
\eqref{eq:escape}. The leading coefficient cannot vanish. Thus \emph{every
sufficiently large} scale ratio works; no assertion is made at $s=1$.

For the two seeds, a signed-mask Pauli expansion checks the commutator
condition without eigenvectors. In the real basis $B_{xz}=X^x Z^z$
(using sitewise binary masks), the coefficient in $[B_{xz},B_{uv}]$
is $(-1)^{z\cdot u}-(-1)^{v\cdot x}$ on $B_{x\oplus u,z\oplus v}$.
At depth three from the right endpoint with $X$, the word with masks
$(1,15)$ has coefficient $-480$ on the 11-site seed and $1440$ on
the 12-site seed. Both occupy the fourth site in. From the left
endpoint the masks $(128,1920)$ and $(256,3840)$ have coefficients
$2240$ and $1024$, respectively. In both blocks $X$ works at either
boundary and the anchors at $1,5,9$ are visible in Table~\ref{tab:seeds}.

\subsection{From one interface to the full path}
Take any finite ordered list of eligible blocks. Scale their Hamiltonians
by $\lambda_j>0$ choosing successive ratios large enough for
\eqref{eq:asym} on each edge. Scaling does not change a block projector
or eigenline condition. Dividing two adjacent scaled Hamiltonians by the
left scale $\lambda_j$ replaces $t$ by $t/\lambda_j$. The factor
$1/\lambda_j$ in the projector derivative cancels the factor
$\lambda_j$ in the tested left commutator. Denote the scaled commutators by $C_j=\Co_{\lambda_j H_j}$.
Turn on $t\sum_e K_e$ in the scaled block sum and let $P(t)$ be the ground
projector. Analyticity near $t=0$ follows, for example, by a Riesz
contour around the isolated simple ground energy of the product.
Let $A_0=\ev_{P(0)}$, $A_1=\frac{d}{dt}\ev_{P(t)}|_{t=0}$, and extend
$q_e$ by tracing out all but the two adjacent blocks. Then
$q_e A_0=0$: a window crossing $e$ has output killed by $O_A$ as above,
and every other allowed window leaves at least one of the two tested
blocks in its centered ground state.

The first-order response is a sum over edges. The contribution of edge
$f$ has the product projectors on blocks outside $f$: the restricted
ground-state resolvent preserves the tensor product with those ground
vectors. If $j$ is outside $f$, its commutator kills that response.
When $f\ne e$, after restriction to $e$ at least one tested block still
has its ground projector, so the centered factor kills the result. For
the response at $e$ itself, differentiating
$\Co_{\lambda_j H_j+\lambda_{j+1}H_{j+1}+t K_e}P(t)=0$ for that
two-block problem shows that the two endpoint contributions are opposite.
Indeed the derivative of the Hamiltonian gives $\Co_{K_e}(P(0))$ in
the image killed by $q_e$. With $\mu_e\ne0$ from \eqref{eq:asym} this gives
\begin{equation}\label{eq:path}
 q_e\!\left(A_1\sum_{j=1}^b c_j C_j\right)=\mu_e(c_j-c_{j+1}),
 \qquad e=(j,j+1).
\end{equation}
The weighted path differences have rank $b-1$, as their joint kernel
is the constant coefficient vector.

For precision, split the domain as a complement to $\ker A_0$ followed
by $\ker A_0$, and split the output as $\im A_0$ and a complement.
The upper-left block of $\ev_{P(t)}$ is invertible for small $t$.
The other three blocks vanish at zero, so in the lower-right Schur
complement the correction involving the two off-diagonal blocks is
$O(t^2)$. On the rows $q_e$, the leading term is $t$ times
\eqref{eq:path}. For $b\ge2$, some $(b-1)$-minor of these rows has nonzero coefficient at
order $t^{b-1}$. Lemma~\ref{l:product} gave rank $D_R-b$ at zero.
Thus the rank is at least $D_R-1$ at small nonzero $t$. The commutator
of the \emph{coupled} Hamiltonian remains nonzero and kills $P(t)$,
so the rank is exactly $D_R-1$. For a single block nothing needs to be
coupled. This proves ground-projector rigidity at every positive sum of
the seed lengths. The same analytic implication works for general $R$
if blocks meeting the stated hypotheses exist. No such seed family
for all $R$ follows from the two finite certificates.

\section{Fixed-temperature genericity}\label{sec:gibbs}
Let $H_*$ be a coupled witness just constructed, or one of the two
individual seeds. Choose a $(D_R-1)$-minor of the ground-projector
evaluation which does not vanish. The evaluation matrix depends linearly
on the state. Since the ground energy is isolated and simple,
$e^{-wH_*}/\tr(e^{-wH_*})\to P_*$ as $w\to\infty$, so this minor
remains nonzero for some finite $w>0$. Given $\beta>0$, replace
$H_*$ by $(w/\beta)H_*$. This produces a nonzero minor at that particular
temperature. As a function of the real fields and couplings with
$\beta$ held fixed, the same minor is real analytic on the full vector
space. The exponential is analytic and its partition function never
vanishes on the real domain. A nonidentically-zero real-analytic function
on a connected open set has measure-zero zero set. Outside it the rank is
at least $D_R-1$. Exclude the scalar Hamiltonian as well, if necessary,
by multiplying the minor by the squared norm of the traceless couplings.
Then $\Co_H\ne0$ is always in the kernel and the claimed rank is exact.

A sum of GKSL dissipators with individual jumps $J_\alpha$ in allowed
intervals has, after scalar shifts of the jumps, canonical noise
$C=\sum_\alpha v_\alpha v_\alpha^*$, where $v_\alpha$ are the coefficients
of the traceless parts in the $F_a$ basis. The shifts change only allowed
coherent terms. Once its stationary generator is a multiple of $\Co_H$,
uniqueness in \eqref{eq:canon} makes $C=0$. Its trace is
$\sum_\alpha\|v_\alpha\|^2$, so every centered jump vanishes.
No step used detailed balance, separate stationarity of windows, or
a positive decomposition of a general signed element of $V_R$.

Finally, for $N=110,\ldots,120$ write $N=110+r=11(10-r)+12r$,
$0\le r\le10$. Adding copies of 11 covers all larger lengths.
This completes the proof of Theorem~\ref{th:main}. Nothing here bounds
the ratios $\lambda_{j+1}/\lambda_j$, the admissible weak coupling, or
the size of a nonzero minor uniformly in $N$. A condition number or a
thermalization time cannot be read off from this existence argument.

\section{One Hamiltonian at many temperatures}\label{sec:temp}
Real analyticity alone cannot show that a given witness works at
$\beta=1$. The integer coefficients allow a separate argument.
Take a fixed algebraic Hermitian $H$ and algebraic real-coordinate bases
of $V_R$ and the Hermitian output space, available from the Pauli
coordinates in \eqref{eq:canon}. For the distinct real eigenvalues $E_a$
the spectral projectors $P_a=\prod_{b\ne a}(H-E_b I)/(E_a-E_b)$ have
algebraic entries. Evaluate on the unnormalized exponential; the positive
normalization factor does not affect real rank. Its matrix is
\[
 M(\beta)=\sum_a e^{-\beta E_a}\,\ev_{P_a}.
\]
Each square minor therefore equals
\begin{equation}\label{eq:exp}
            F(\beta)=\sum_{\omega} c_\omega e^{-\beta\omega},
       \qquad \omega\in\overline{\mathbb Q}\cap\R,\quad
              c_\omega\in\overline{\mathbb Q}\cap\R ,
\end{equation}
where equal sums of energies are grouped before taking distinct $\omega$.
For a minor of order $D_R-1$ nonzero at the unique ground projector,
the coefficient at $(D_R-1)E_0$ is the nonzero ground minor itself.
Only ground energies attain this smallest exponent sum. In particular
$F$ is not identically zero.

For nonzero algebraic $\beta$, the numbers $-\beta\omega$ in
\eqref{eq:exp} are distinct algebraic numbers. The Lindemann--Weierstrass
theorem gives linear independence of their exponentials over the
algebraic numbers \cite[\S2.3]{chonev}. Thus $F(\beta)\ne0$.
This reasoning puts no arithmetic restriction on a generator tested
against the Gibbs state. It only uses algebraicity of a fixed basis and
of $H$. The seeds are integer matrices. For longer chains, the successive
scales and the nonzero final coupling can be chosen in open real intervals,
so they can all be rational; take $X\otimes X$ for each coupling.
Explicit values for these long-chain parameters are not supplied.

If $F$ has $k$ distinct exponents with nonzero real coefficients, it has
at most $k-1$ real zeros counting multiplicity. Divide by one exponential,
differentiate, and apply Rolle's theorem and induction to the remaining
$k-1$ terms on any finite interval. Any positive temperature with extra
kernel must be a zero of this one minor. This proves
Theorem~\ref{th:temp}. One cannot omit the grouping or upgrade the
argument to all real $\beta$. For example $e^{0}e^{-2\beta}=e^{-\beta}
e^{-\beta}$ identically. For $H=\operatorname{diag}(0,1)$ the
one-dimensional space spanned by the trace-annihilating Hermiticity-preserving
map $T(D)=(D_{00}-2D_{11})\operatorname{diag}(1,-1)$ loses rank at
$\beta=\log 2$. This illustrates the limitation of the exponential
argument, not an extra-kernel temperature for one of the spin-chain
witnesses.

\paragraph{Scope.}
Four is the interval length of both the permitted jumps and the coherent
terms. Unrestricted Hamiltonian compensation, ancillas, time-dependent
protocols and quasilocal tails are different questions. Exact stationarity
does not estimate the error of a truncated bath. The proof does not
establish the existence of suitable seeds for every range, and does not
resolve optimal chain lengths. Its computational inputs are finite-field
identities for the printed Hamiltonians, not direct calculations of
long-chain Gibbs matrices. They can be tested with ordinary integer and
polynomial arithmetic using the accompanying verifier. An independent implementation starting
from Table~\ref{tab:seeds} reproduced the scalar moments, polynomial
and factor checks, parent determinants and boundary commutators for
both seeds. The argument is computer-assisted, not a formal proof.

\section*{AI disclosure}
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}

%% file: figures/anchors.tex
\begin{tikzpicture}[x=1pt,y=1pt,inner sep=0pt,outer sep=0pt,font=\sffamily\footnotesize,text=ink]
\node[anchor=west,font=\sffamily\bfseries\footnotesize] at (0.000,65.000){Chain sites};
\draw[ink,line width=.65pt] (8.0000,37.0000) -- (193.0000,37.0000);
\path[fill=teal] (14.0000,37.0000) circle[radius=3.3pt];
\path[draw=ink!70,fill=white,line width=.7pt] (33.0000,37.0000) circle[radius=3.3pt];
\path[draw=ink!70,fill=white,line width=.7pt] (52.0000,37.0000) circle[radius=3.3pt];
\path[draw=ink!70,fill=white,line width=.7pt] (71.0000,37.0000) circle[radius=3.3pt];
\path[fill=teal] (90.0000,37.0000) circle[radius=3.3pt];
\path[draw=ink!70,fill=white,line width=.7pt] (109.0000,37.0000) circle[radius=3.3pt];
\path[draw=ink!70,fill=white,line width=.7pt] (128.0000,37.0000) circle[radius=3.3pt];
\path[draw=ink!70,fill=white,line width=.7pt] (147.0000,37.0000) circle[radius=3.3pt];
\path[fill=teal] (166.0000,37.0000) circle[radius=3.3pt];
\path[draw=ink!70,fill=white,line width=.7pt] (185.0000,37.0000) circle[radius=3.3pt];
\node[font=\sffamily\bfseries\footnotesize] at (14.000,22.000){1};
\node[font=\sffamily\bfseries\footnotesize] at (90.000,22.000){5};
\node[font=\sffamily\bfseries\footnotesize] at (166.000,22.000){9};
\node[] at (215.000,37.000){$\cdots$};
\draw[ink!25] (238.0000,2.0000) -- (238.0000,66.0000);
\node[anchor=west,font=\sffamily\bfseries\footnotesize] at (253.000,65.000){Forbidden pairs};
\draw[teal,line width=1pt] (270.0000,10.0000) -- (329.0000,48.0000);
\draw[teal,line width=1pt] (329.0000,48.0000) -- (387.0000,10.0000);
\draw[teal,line width=1pt] (270.0000,10.0000) -- (387.0000,10.0000);
\path[draw=teal,fill=white,line width=1pt] (270.0000,10.0000) circle[radius=9.3pt];
\node[] at (270.000,10.000){$X_{1}$};
\path[draw=teal,fill=white,line width=1pt] (329.0000,48.0000) circle[radius=9.3pt];
\node[] at (329.000,48.000){$X_{5}$};
\path[draw=teal,fill=white,line width=1pt] (387.0000,10.0000) circle[radius=9.3pt];
\node[] at (387.000,10.000){$X_{9}$};
\node[anchor=west] at (15.000,4.000){Filled sites are the three selected $X$-field anchors.};
\end{tikzpicture}

%% file: figures/sieve.tex
\begin{tikzpicture}[x=1pt,y=1pt,inner sep=0pt,outer sep=0pt,font=\sffamily\footnotesize,text=ink]
\node[anchor=west,font=\sffamily\bfseries\footnotesize] at (0.000,166.000){11-site seed};
\node[anchor=center] at (235.000,166.000){Degree of a possible rational factor};
\node[font=\sffamily\bfseries\footnotesize] at (401.000,166.000){Count};
\node[anchor=east] at (56.000,150.000){$p=1009$};
\path[fill=back] (64.0000,146.2000) rectangle (354.0000,153.8000);
\draw[teal,line width=.34pt] (64.5670,146.4000) -- (64.5670,153.6000);
\draw[teal,line width=.34pt] (64.8504,146.4000) -- (64.8504,153.6000);
\draw[teal,line width=.34pt] (65.4174,146.4000) -- (65.4174,153.6000);
\draw[teal,line width=.34pt] (65.7009,146.4000) -- (65.7009,153.6000);
\draw[teal,line width=.34pt] (66.5513,146.4000) -- (66.5513,153.6000);
\draw[teal,line width=.34pt] (67.9687,146.4000) -- (67.9687,153.6000);
\draw[teal,line width=.34pt] (68.8192,146.4000) -- (68.8192,153.6000);
\draw[teal,line width=.34pt] (69.1026,146.4000) -- (69.1026,153.6000);
\draw[teal,line width=.34pt] (69.6696,146.4000) -- (69.6696,153.6000);
\draw[teal,line width=.34pt] (69.9531,146.4000) -- (69.9531,153.6000);
\draw[teal,line width=.34pt] (70.8035,146.4000) -- (70.8035,153.6000);
\draw[teal,line width=.34pt] (72.5044,146.4000) -- (72.5044,153.6000);
\draw[teal,line width=.34pt] (73.3548,146.4000) -- (73.3548,153.6000);
\draw[teal,line width=.34pt] (73.6383,146.4000) -- (73.6383,153.6000);
\draw[teal,line width=.34pt] (74.2053,146.4000) -- (74.2053,153.6000);
\draw[teal,line width=.34pt] (74.4888,146.4000) -- (74.4888,153.6000);
\draw[teal,line width=.34pt] (75.3392,146.4000) -- (75.3392,153.6000);
\draw[teal,line width=.34pt] (75.9062,146.4000) -- (75.9062,153.6000);
\draw[teal,line width=.34pt] (76.7566,146.4000) -- (76.7566,153.6000);
\draw[teal,line width=.34pt] (77.0401,146.4000) -- (77.0401,153.6000);
\draw[teal,line width=.34pt] (77.6070,146.4000) -- (77.6070,153.6000);
\draw[teal,line width=.34pt] (77.8905,146.4000) -- (77.8905,153.6000);
\draw[teal,line width=.34pt] (78.4575,146.4000) -- (78.4575,153.6000);
\draw[teal,line width=.34pt] (78.7410,146.4000) -- (78.7410,153.6000);
\draw[teal,line width=.34pt] (79.5914,146.4000) -- (79.5914,153.6000);
\draw[teal,line width=.34pt] (80.1584,146.4000) -- (80.1584,153.6000);
\draw[teal,line width=.34pt] (81.0088,146.4000) -- (81.0088,153.6000);
\draw[teal,line width=.34pt] (81.2923,146.4000) -- (81.2923,153.6000);
\draw[teal,line width=.34pt] (81.8592,146.4000) -- (81.8592,153.6000);
\draw[teal,line width=.34pt] (82.1427,146.4000) -- (82.1427,153.6000);
\draw[teal,line width=.34pt] (82.9932,146.4000) -- (82.9932,153.6000);
\draw[teal,line width=.34pt] (84.1271,146.4000) -- (84.1271,153.6000);
\draw[teal,line width=.34pt] (84.6940,146.4000) -- (84.6940,153.6000);
\draw[teal,line width=.34pt] (84.9775,146.4000) -- (84.9775,153.6000);
\draw[teal,line width=.34pt] (85.2610,146.4000) -- (85.2610,153.6000);
\draw[teal,line width=.34pt] (85.5445,146.4000) -- (85.5445,153.6000);
\draw[teal,line width=.34pt] (85.8280,146.4000) -- (85.8280,153.6000);
\draw[teal,line width=.34pt] (86.1114,146.4000) -- (86.1114,153.6000);
\draw[teal,line width=.34pt] (86.3949,146.4000) -- (86.3949,153.6000);
\draw[teal,line width=.34pt] (86.6784,146.4000) -- (86.6784,153.6000);
\draw[teal,line width=.34pt] (86.9619,146.4000) -- (86.9619,153.6000);
\draw[teal,line width=.34pt] (87.5288,146.4000) -- (87.5288,153.6000);
\draw[teal,line width=.34pt] (88.3793,146.4000) -- (88.3793,153.6000);
\draw[teal,line width=.34pt] (88.9462,146.4000) -- (88.9462,153.6000);
\draw[teal,line width=.34pt] (89.2297,146.4000) -- (89.2297,153.6000);
\draw[teal,line width=.34pt] (89.5132,146.4000) -- (89.5132,153.6000);
\draw[teal,line width=.34pt] (89.7967,146.4000) -- (89.7967,153.6000);
\draw[teal,line width=.34pt] (90.0802,146.4000) -- (90.0802,153.6000);
\draw[teal,line width=.34pt] (90.3636,146.4000) -- (90.3636,153.6000);
\draw[teal,line width=.34pt] (90.6471,146.4000) -- (90.6471,153.6000);
\draw[teal,line width=.34pt] (90.9306,146.4000) -- (90.9306,153.6000);
\draw[teal,line width=.34pt] (91.2141,146.4000) -- (91.2141,153.6000);
\draw[teal,line width=.34pt] (91.7810,146.4000) -- (91.7810,153.6000);
\draw[teal,line width=.34pt] (92.9150,146.4000) -- (92.9150,153.6000);
\draw[teal,line width=.34pt] (93.7654,146.4000) -- (93.7654,153.6000);
\draw[teal,line width=.34pt] (94.0489,146.4000) -- (94.0489,153.6000);
\draw[teal,line width=.34pt] (94.6158,146.4000) -- (94.6158,153.6000);
\draw[teal,line width=.34pt] (94.8993,146.4000) -- (94.8993,153.6000);
\draw[teal,line width=.34pt] (95.7498,146.4000) -- (95.7498,153.6000);
\draw[teal,line width=.34pt] (96.3167,146.4000) -- (96.3167,153.6000);
\draw[teal,line width=.34pt] (97.1672,146.4000) -- (97.1672,153.6000);
\draw[teal,line width=.34pt] (97.4506,146.4000) -- (97.4506,153.6000);
\draw[teal,line width=.34pt] (98.0176,146.4000) -- (98.0176,153.6000);
\draw[teal,line width=.34pt] (98.3011,146.4000) -- (98.3011,153.6000);
\draw[teal,line width=.34pt] (98.8680,146.4000) -- (98.8680,153.6000);
\draw[teal,line width=.34pt] (99.1515,146.4000) -- (99.1515,153.6000);
\draw[teal,line width=.34pt] (100.0020,146.4000) -- (100.0020,153.6000);
\draw[teal,line width=.34pt] (100.5689,146.4000) -- (100.5689,153.6000);
\draw[teal,line width=.34pt] (101.4194,146.4000) -- (101.4194,153.6000);
\draw[teal,line width=.34pt] (101.7028,146.4000) -- (101.7028,153.6000);
\draw[teal,line width=.34pt] (102.2698,146.4000) -- (102.2698,153.6000);
\draw[teal,line width=.34pt] (102.5533,146.4000) -- (102.5533,153.6000);
\draw[teal,line width=.34pt] (103.4037,146.4000) -- (103.4037,153.6000);
\draw[teal,line width=.34pt] (105.1046,146.4000) -- (105.1046,153.6000);
\draw[teal,line width=.34pt] (105.9550,146.4000) -- (105.9550,153.6000);
\draw[teal,line width=.34pt] (106.2385,146.4000) -- (106.2385,153.6000);
\draw[teal,line width=.34pt] (106.8055,146.4000) -- (106.8055,153.6000);
\draw[teal,line width=.34pt] (107.0890,146.4000) -- (107.0890,153.6000);
\draw[teal,line width=.34pt] (107.9394,146.4000) -- (107.9394,153.6000);
\draw[teal,line width=.34pt] (109.3568,146.4000) -- (109.3568,153.6000);
\draw[teal,line width=.34pt] (110.2072,146.4000) -- (110.2072,153.6000);
\draw[teal,line width=.34pt] (110.4907,146.4000) -- (110.4907,153.6000);
\draw[teal,line width=.34pt] (111.0577,146.4000) -- (111.0577,153.6000);
\draw[teal,line width=.34pt] (111.3412,146.4000) -- (111.3412,153.6000);
\draw[teal,line width=.34pt] (112.1916,146.4000) -- (112.1916,153.6000);
\draw[teal,line width=.34pt] (139.6891,146.4000) -- (139.6891,153.6000);
\draw[teal,line width=.34pt] (140.5396,146.4000) -- (140.5396,153.6000);
\draw[teal,line width=.34pt] (140.8231,146.4000) -- (140.8231,153.6000);
\draw[teal,line width=.34pt] (141.3900,146.4000) -- (141.3900,153.6000);
\draw[teal,line width=.34pt] (141.6735,146.4000) -- (141.6735,153.6000);
\draw[teal,line width=.34pt] (142.5239,146.4000) -- (142.5239,153.6000);
\draw[teal,line width=.34pt] (143.9413,146.4000) -- (143.9413,153.6000);
\draw[teal,line width=.34pt] (144.7918,146.4000) -- (144.7918,153.6000);
\draw[teal,line width=.34pt] (145.0753,146.4000) -- (145.0753,153.6000);
\draw[teal,line width=.34pt] (145.6422,146.4000) -- (145.6422,153.6000);
\draw[teal,line width=.34pt] (145.9257,146.4000) -- (145.9257,153.6000);
\draw[teal,line width=.34pt] (146.7761,146.4000) -- (146.7761,153.6000);
\draw[teal,line width=.34pt] (148.4770,146.4000) -- (148.4770,153.6000);
\draw[teal,line width=.34pt] (149.3275,146.4000) -- (149.3275,153.6000);
\draw[teal,line width=.34pt] (149.6109,146.4000) -- (149.6109,153.6000);
\draw[teal,line width=.34pt] (150.1779,146.4000) -- (150.1779,153.6000);
\draw[teal,line width=.34pt] (150.4614,146.4000) -- (150.4614,153.6000);
\draw[teal,line width=.34pt] (151.3118,146.4000) -- (151.3118,153.6000);
\draw[teal,line width=.34pt] (151.8788,146.4000) -- (151.8788,153.6000);
\draw[teal,line width=.34pt] (152.7292,146.4000) -- (152.7292,153.6000);
\draw[teal,line width=.34pt] (153.0127,146.4000) -- (153.0127,153.6000);
\draw[teal,line width=.34pt] (153.5797,146.4000) -- (153.5797,153.6000);
\draw[teal,line width=.34pt] (153.8631,146.4000) -- (153.8631,153.6000);
\draw[teal,line width=.34pt] (154.4301,146.4000) -- (154.4301,153.6000);
\draw[teal,line width=.34pt] (154.7136,146.4000) -- (154.7136,153.6000);
\draw[teal,line width=.34pt] (155.2805,146.4000) -- (155.2805,153.6000);
\draw[teal,line width=.34pt] (155.5640,146.4000) -- (155.5640,153.6000);
\draw[teal,line width=.34pt] (156.1310,146.4000) -- (156.1310,153.6000);
\draw[teal,line width=.34pt] (156.4145,146.4000) -- (156.4145,153.6000);
\draw[teal,line width=.34pt] (156.9814,146.4000) -- (156.9814,153.6000);
\draw[teal,line width=.34pt] (157.2649,146.4000) -- (157.2649,153.6000);
\draw[teal,line width=.34pt] (157.8319,146.4000) -- (157.8319,153.6000);
\draw[teal,line width=.34pt] (158.1153,146.4000) -- (158.1153,153.6000);
\draw[teal,line width=.34pt] (158.6823,146.4000) -- (158.6823,153.6000);
\draw[teal,line width=.34pt] (158.9658,146.4000) -- (158.9658,153.6000);
\draw[teal,line width=.34pt] (159.5327,146.4000) -- (159.5327,153.6000);
\draw[teal,line width=.34pt] (159.8162,146.4000) -- (159.8162,153.6000);
\draw[teal,line width=.34pt] (160.0997,146.4000) -- (160.0997,153.6000);
\draw[teal,line width=.34pt] (160.6667,146.4000) -- (160.6667,153.6000);
\draw[teal,line width=.34pt] (160.9501,146.4000) -- (160.9501,153.6000);
\draw[teal,line width=.34pt] (161.2336,146.4000) -- (161.2336,153.6000);
\draw[teal,line width=.34pt] (161.5171,146.4000) -- (161.5171,153.6000);
\draw[teal,line width=.34pt] (161.8006,146.4000) -- (161.8006,153.6000);
\draw[teal,line width=.34pt] (162.0841,146.4000) -- (162.0841,153.6000);
\draw[teal,line width=.34pt] (162.3675,146.4000) -- (162.3675,153.6000);
\draw[teal,line width=.34pt] (162.6510,146.4000) -- (162.6510,153.6000);
\draw[teal,line width=.34pt] (162.9345,146.4000) -- (162.9345,153.6000);
\draw[teal,line width=.34pt] (163.2180,146.4000) -- (163.2180,153.6000);
\draw[teal,line width=.34pt] (163.5015,146.4000) -- (163.5015,153.6000);
\draw[teal,line width=.34pt] (164.0684,146.4000) -- (164.0684,153.6000);
\draw[teal,line width=.34pt] (164.3519,146.4000) -- (164.3519,153.6000);
\draw[teal,line width=.34pt] (164.9189,146.4000) -- (164.9189,153.6000);
\draw[teal,line width=.34pt] (165.2023,146.4000) -- (165.2023,153.6000);
\draw[teal,line width=.34pt] (165.4858,146.4000) -- (165.4858,153.6000);
\draw[teal,line width=.34pt] (165.7693,146.4000) -- (165.7693,153.6000);
\draw[teal,line width=.34pt] (166.0528,146.4000) -- (166.0528,153.6000);
\draw[teal,line width=.34pt] (166.3363,146.4000) -- (166.3363,153.6000);
\draw[teal,line width=.34pt] (166.6197,146.4000) -- (166.6197,153.6000);
\draw[teal,line width=.34pt] (166.9032,146.4000) -- (166.9032,153.6000);
\draw[teal,line width=.34pt] (167.1867,146.4000) -- (167.1867,153.6000);
\draw[teal,line width=.34pt] (167.4702,146.4000) -- (167.4702,153.6000);
\draw[teal,line width=.34pt] (167.7537,146.4000) -- (167.7537,153.6000);
\draw[teal,line width=.34pt] (168.3206,146.4000) -- (168.3206,153.6000);
\draw[teal,line width=.34pt] (168.6041,146.4000) -- (168.6041,153.6000);
\draw[teal,line width=.34pt] (168.8876,146.4000) -- (168.8876,153.6000);
\draw[teal,line width=.34pt] (169.4545,146.4000) -- (169.4545,153.6000);
\draw[teal,line width=.34pt] (169.7380,146.4000) -- (169.7380,153.6000);
\draw[teal,line width=.34pt] (170.0215,146.4000) -- (170.0215,153.6000);
\draw[teal,line width=.34pt] (170.5885,146.4000) -- (170.5885,153.6000);
\draw[teal,line width=.34pt] (170.8719,146.4000) -- (170.8719,153.6000);
\draw[teal,line width=.34pt] (171.1554,146.4000) -- (171.1554,153.6000);
\draw[teal,line width=.34pt] (171.7224,146.4000) -- (171.7224,153.6000);
\draw[teal,line width=.34pt] (172.0059,146.4000) -- (172.0059,153.6000);
\draw[teal,line width=.34pt] (172.2893,146.4000) -- (172.2893,153.6000);
\draw[teal,line width=.34pt] (172.8563,146.4000) -- (172.8563,153.6000);
\draw[teal,line width=.34pt] (173.1398,146.4000) -- (173.1398,153.6000);
\draw[teal,line width=.34pt] (173.4233,146.4000) -- (173.4233,153.6000);
\draw[teal,line width=.34pt] (173.9902,146.4000) -- (173.9902,153.6000);
\draw[teal,line width=.34pt] (174.2737,146.4000) -- (174.2737,153.6000);
\draw[teal,line width=.34pt] (174.5572,146.4000) -- (174.5572,153.6000);
\draw[teal,line width=.34pt] (174.8407,146.4000) -- (174.8407,153.6000);
\draw[teal,line width=.34pt] (175.1241,146.4000) -- (175.1241,153.6000);
\draw[teal,line width=.34pt] (175.4076,146.4000) -- (175.4076,153.6000);
\draw[teal,line width=.34pt] (175.6911,146.4000) -- (175.6911,153.6000);
\draw[teal,line width=.34pt] (175.9746,146.4000) -- (175.9746,153.6000);
\draw[teal,line width=.34pt] (176.2581,146.4000) -- (176.2581,153.6000);
\draw[teal,line width=.34pt] (176.5415,146.4000) -- (176.5415,153.6000);
\draw[teal,line width=.34pt] (176.8250,146.4000) -- (176.8250,153.6000);
\draw[teal,line width=.34pt] (177.3920,146.4000) -- (177.3920,153.6000);
\draw[teal,line width=.34pt] (177.6755,146.4000) -- (177.6755,153.6000);
\draw[teal,line width=.34pt] (178.2424,146.4000) -- (178.2424,153.6000);
\draw[teal,line width=.34pt] (178.5259,146.4000) -- (178.5259,153.6000);
\draw[teal,line width=.34pt] (178.8094,146.4000) -- (178.8094,153.6000);
\draw[teal,line width=.34pt] (179.0929,146.4000) -- (179.0929,153.6000);
\draw[teal,line width=.34pt] (179.3763,146.4000) -- (179.3763,153.6000);
\draw[teal,line width=.34pt] (179.6598,146.4000) -- (179.6598,153.6000);
\draw[teal,line width=.34pt] (179.9433,146.4000) -- (179.9433,153.6000);
\draw[teal,line width=.34pt] (180.2268,146.4000) -- (180.2268,153.6000);
\draw[teal,line width=.34pt] (180.5103,146.4000) -- (180.5103,153.6000);
\draw[teal,line width=.34pt] (180.7937,146.4000) -- (180.7937,153.6000);
\draw[teal,line width=.34pt] (181.0772,146.4000) -- (181.0772,153.6000);
\draw[teal,line width=.34pt] (181.6442,146.4000) -- (181.6442,153.6000);
\draw[teal,line width=.34pt] (181.9277,146.4000) -- (181.9277,153.6000);
\draw[teal,line width=.34pt] (182.2111,146.4000) -- (182.2111,153.6000);
\draw[teal,line width=.34pt] (182.7781,146.4000) -- (182.7781,153.6000);
\draw[teal,line width=.34pt] (183.0616,146.4000) -- (183.0616,153.6000);
\draw[teal,line width=.34pt] (183.6285,146.4000) -- (183.6285,153.6000);
\draw[teal,line width=.34pt] (183.9120,146.4000) -- (183.9120,153.6000);
\draw[teal,line width=.34pt] (184.4790,146.4000) -- (184.4790,153.6000);
\draw[teal,line width=.34pt] (184.7625,146.4000) -- (184.7625,153.6000);
\draw[teal,line width=.34pt] (185.3294,146.4000) -- (185.3294,153.6000);
\draw[teal,line width=.34pt] (185.6129,146.4000) -- (185.6129,153.6000);
\draw[teal,line width=.34pt] (186.1799,146.4000) -- (186.1799,153.6000);
\draw[teal,line width=.34pt] (186.4633,146.4000) -- (186.4633,153.6000);
\draw[teal,line width=.34pt] (187.0303,146.4000) -- (187.0303,153.6000);
\draw[teal,line width=.34pt] (187.3138,146.4000) -- (187.3138,153.6000);
\draw[teal,line width=.34pt] (187.8807,146.4000) -- (187.8807,153.6000);
\draw[teal,line width=.34pt] (188.1642,146.4000) -- (188.1642,153.6000);
\draw[teal,line width=.34pt] (188.7312,146.4000) -- (188.7312,153.6000);
\draw[teal,line width=.34pt] (189.0147,146.4000) -- (189.0147,153.6000);
\draw[teal,line width=.34pt] (189.5816,146.4000) -- (189.5816,153.6000);
\draw[teal,line width=.34pt] (189.8651,146.4000) -- (189.8651,153.6000);
\draw[teal,line width=.34pt] (190.4321,146.4000) -- (190.4321,153.6000);
\draw[teal,line width=.34pt] (190.7155,146.4000) -- (190.7155,153.6000);
\draw[teal,line width=.34pt] (191.2825,146.4000) -- (191.2825,153.6000);
\draw[teal,line width=.34pt] (191.5660,146.4000) -- (191.5660,153.6000);
\draw[teal,line width=.34pt] (192.1329,146.4000) -- (192.1329,153.6000);
\draw[teal,line width=.34pt] (192.4164,146.4000) -- (192.4164,153.6000);
\draw[teal,line width=.34pt] (193.2669,146.4000) -- (193.2669,153.6000);
\draw[teal,line width=.34pt] (193.5503,146.4000) -- (193.5503,153.6000);
\draw[teal,line width=.34pt] (194.1173,146.4000) -- (194.1173,153.6000);
\draw[teal,line width=.34pt] (194.4008,146.4000) -- (194.4008,153.6000);
\draw[teal,line width=.34pt] (194.9677,146.4000) -- (194.9677,153.6000);
\draw[teal,line width=.34pt] (195.2512,146.4000) -- (195.2512,153.6000);
\draw[teal,line width=.34pt] (195.8182,146.4000) -- (195.8182,153.6000);
\draw[teal,line width=.34pt] (196.1017,146.4000) -- (196.1017,153.6000);
\draw[teal,line width=.34pt] (196.6686,146.4000) -- (196.6686,153.6000);
\draw[teal,line width=.34pt] (196.9521,146.4000) -- (196.9521,153.6000);
\draw[teal,line width=.34pt] (197.5191,146.4000) -- (197.5191,153.6000);
\draw[teal,line width=.34pt] (197.8025,146.4000) -- (197.8025,153.6000);
\draw[teal,line width=.34pt] (198.3695,146.4000) -- (198.3695,153.6000);
\draw[teal,line width=.34pt] (198.6530,146.4000) -- (198.6530,153.6000);
\draw[teal,line width=.34pt] (199.2199,146.4000) -- (199.2199,153.6000);
\draw[teal,line width=.34pt] (199.5034,146.4000) -- (199.5034,153.6000);
\draw[teal,line width=.34pt] (200.0704,146.4000) -- (200.0704,153.6000);
\draw[teal,line width=.34pt] (200.3539,146.4000) -- (200.3539,153.6000);
\draw[teal,line width=.34pt] (200.9208,146.4000) -- (200.9208,153.6000);
\draw[teal,line width=.34pt] (201.2043,146.4000) -- (201.2043,153.6000);
\draw[teal,line width=.34pt] (201.7713,146.4000) -- (201.7713,153.6000);
\draw[teal,line width=.34pt] (202.0547,146.4000) -- (202.0547,153.6000);
\draw[teal,line width=.34pt] (202.9052,146.4000) -- (202.9052,153.6000);
\draw[teal,line width=.34pt] (204.0391,146.4000) -- (204.0391,153.6000);
\draw[teal,line width=.34pt] (204.6061,146.4000) -- (204.6061,153.6000);
\draw[teal,line width=.34pt] (204.8895,146.4000) -- (204.8895,153.6000);
\draw[teal,line width=.34pt] (205.1730,146.4000) -- (205.1730,153.6000);
\draw[teal,line width=.34pt] (205.4565,146.4000) -- (205.4565,153.6000);
\draw[teal,line width=.34pt] (205.7400,146.4000) -- (205.7400,153.6000);
\draw[teal,line width=.34pt] (206.0235,146.4000) -- (206.0235,153.6000);
\draw[teal,line width=.34pt] (206.3069,146.4000) -- (206.3069,153.6000);
\draw[teal,line width=.34pt] (206.5904,146.4000) -- (206.5904,153.6000);
\draw[teal,line width=.34pt] (206.8739,146.4000) -- (206.8739,153.6000);
\draw[teal,line width=.34pt] (207.4409,146.4000) -- (207.4409,153.6000);
\draw[teal,line width=.34pt] (208.2913,146.4000) -- (208.2913,153.6000);
\draw[teal,line width=.34pt] (208.8583,146.4000) -- (208.8583,153.6000);
\draw[teal,line width=.34pt] (209.1417,146.4000) -- (209.1417,153.6000);
\draw[teal,line width=.34pt] (209.4252,146.4000) -- (209.4252,153.6000);
\draw[teal,line width=.34pt] (209.7087,146.4000) -- (209.7087,153.6000);
\draw[teal,line width=.34pt] (209.9922,146.4000) -- (209.9922,153.6000);
\draw[teal,line width=.34pt] (210.2757,146.4000) -- (210.2757,153.6000);
\draw[teal,line width=.34pt] (210.5591,146.4000) -- (210.5591,153.6000);
\draw[teal,line width=.34pt] (210.8426,146.4000) -- (210.8426,153.6000);
\draw[teal,line width=.34pt] (211.1261,146.4000) -- (211.1261,153.6000);
\draw[teal,line width=.34pt] (211.6931,146.4000) -- (211.6931,153.6000);
\draw[teal,line width=.34pt] (212.8270,146.4000) -- (212.8270,153.6000);
\draw[teal,line width=.34pt] (213.6774,146.4000) -- (213.6774,153.6000);
\draw[teal,line width=.34pt] (213.9609,146.4000) -- (213.9609,153.6000);
\draw[teal,line width=.34pt] (214.5279,146.4000) -- (214.5279,153.6000);
\draw[teal,line width=.34pt] (214.8113,146.4000) -- (214.8113,153.6000);
\draw[teal,line width=.34pt] (215.6618,146.4000) -- (215.6618,153.6000);
\draw[teal,line width=.34pt] (216.2287,146.4000) -- (216.2287,153.6000);
\draw[teal,line width=.34pt] (217.0792,146.4000) -- (217.0792,153.6000);
\draw[teal,line width=.34pt] (217.3627,146.4000) -- (217.3627,153.6000);
\draw[teal,line width=.34pt] (217.9296,146.4000) -- (217.9296,153.6000);
\draw[teal,line width=.34pt] (218.2131,146.4000) -- (218.2131,153.6000);
\draw[teal,line width=.34pt] (218.7801,146.4000) -- (218.7801,153.6000);
\draw[teal,line width=.34pt] (219.0635,146.4000) -- (219.0635,153.6000);
\draw[teal,line width=.34pt] (219.9140,146.4000) -- (219.9140,153.6000);
\draw[teal,line width=.34pt] (220.4809,146.4000) -- (220.4809,153.6000);
\draw[teal,line width=.34pt] (221.3314,146.4000) -- (221.3314,153.6000);
\draw[teal,line width=.34pt] (221.6149,146.4000) -- (221.6149,153.6000);
\draw[teal,line width=.34pt] (222.1818,146.4000) -- (222.1818,153.6000);
\draw[teal,line width=.34pt] (222.4653,146.4000) -- (222.4653,153.6000);
\draw[teal,line width=.34pt] (223.3157,146.4000) -- (223.3157,153.6000);
\draw[teal,line width=.34pt] (225.0166,146.4000) -- (225.0166,153.6000);
\draw[teal,line width=.34pt] (225.8671,146.4000) -- (225.8671,153.6000);
\draw[teal,line width=.34pt] (226.1505,146.4000) -- (226.1505,153.6000);
\draw[teal,line width=.34pt] (226.7175,146.4000) -- (226.7175,153.6000);
\draw[teal,line width=.34pt] (227.0010,146.4000) -- (227.0010,153.6000);
\draw[teal,line width=.34pt] (227.8514,146.4000) -- (227.8514,153.6000);
\draw[teal,line width=.34pt] (229.2688,146.4000) -- (229.2688,153.6000);
\draw[teal,line width=.34pt] (229.5523,146.4000) -- (229.5523,153.6000);
\draw[teal,line width=.34pt] (230.1193,146.4000) -- (230.1193,153.6000);
\draw[teal,line width=.34pt] (230.4027,146.4000) -- (230.4027,153.6000);
\draw[teal,line width=.34pt] (230.6862,146.4000) -- (230.6862,153.6000);
\draw[teal,line width=.34pt] (230.9697,146.4000) -- (230.9697,153.6000);
\draw[teal,line width=.34pt] (231.2532,146.4000) -- (231.2532,153.6000);
\draw[teal,line width=.34pt] (231.5367,146.4000) -- (231.5367,153.6000);
\draw[teal,line width=.34pt] (232.1036,146.4000) -- (232.1036,153.6000);
\draw[teal,line width=.34pt] (232.3871,146.4000) -- (232.3871,153.6000);
\draw[teal,line width=.34pt] (233.8045,146.4000) -- (233.8045,153.6000);
\draw[teal,line width=.34pt] (234.6549,146.4000) -- (234.6549,153.6000);
\draw[teal,line width=.34pt] (234.9384,146.4000) -- (234.9384,153.6000);
\draw[teal,line width=.34pt] (235.5054,146.4000) -- (235.5054,153.6000);
\draw[teal,line width=.34pt] (235.7889,146.4000) -- (235.7889,153.6000);
\draw[teal,line width=.34pt] (236.6393,146.4000) -- (236.6393,153.6000);
\draw[teal,line width=.34pt] (238.3402,146.4000) -- (238.3402,153.6000);
\draw[teal,line width=.34pt] (239.1906,146.4000) -- (239.1906,153.6000);
\draw[teal,line width=.34pt] (239.4741,146.4000) -- (239.4741,153.6000);
\draw[teal,line width=.34pt] (240.0411,146.4000) -- (240.0411,153.6000);
\draw[teal,line width=.34pt] (240.3245,146.4000) -- (240.3245,153.6000);
\draw[teal,line width=.34pt] (241.1750,146.4000) -- (241.1750,153.6000);
\draw[teal,line width=.34pt] (241.7419,146.4000) -- (241.7419,153.6000);
\draw[teal,line width=.34pt] (242.5924,146.4000) -- (242.5924,153.6000);
\draw[teal,line width=.34pt] (242.8759,146.4000) -- (242.8759,153.6000);
\draw[teal,line width=.34pt] (243.4428,146.4000) -- (243.4428,153.6000);
\draw[teal,line width=.34pt] (243.7263,146.4000) -- (243.7263,153.6000);
\draw[teal,line width=.34pt] (244.2933,146.4000) -- (244.2933,153.6000);
\draw[teal,line width=.34pt] (244.5767,146.4000) -- (244.5767,153.6000);
\draw[teal,line width=.34pt] (245.4272,146.4000) -- (245.4272,153.6000);
\draw[teal,line width=.34pt] (245.9941,146.4000) -- (245.9941,153.6000);
\draw[teal,line width=.34pt] (246.8446,146.4000) -- (246.8446,153.6000);
\draw[teal,line width=.34pt] (247.1281,146.4000) -- (247.1281,153.6000);
\draw[teal,line width=.34pt] (247.6950,146.4000) -- (247.6950,153.6000);
\draw[teal,line width=.34pt] (247.9785,146.4000) -- (247.9785,153.6000);
\draw[teal,line width=.34pt] (248.8289,146.4000) -- (248.8289,153.6000);
\draw[teal,line width=.34pt] (249.9629,146.4000) -- (249.9629,153.6000);
\draw[teal,line width=.34pt] (250.5298,146.4000) -- (250.5298,153.6000);
\draw[teal,line width=.34pt] (250.8133,146.4000) -- (250.8133,153.6000);
\draw[teal,line width=.34pt] (251.0968,146.4000) -- (251.0968,153.6000);
\draw[teal,line width=.34pt] (251.3803,146.4000) -- (251.3803,153.6000);
\draw[teal,line width=.34pt] (251.6637,146.4000) -- (251.6637,153.6000);
\draw[teal,line width=.34pt] (251.9472,146.4000) -- (251.9472,153.6000);
\draw[teal,line width=.34pt] (252.2307,146.4000) -- (252.2307,153.6000);
\draw[teal,line width=.34pt] (252.5142,146.4000) -- (252.5142,153.6000);
\draw[teal,line width=.34pt] (252.7977,146.4000) -- (252.7977,153.6000);
\draw[teal,line width=.34pt] (253.3646,146.4000) -- (253.3646,153.6000);
\draw[teal,line width=.34pt] (254.2151,146.4000) -- (254.2151,153.6000);
\draw[teal,line width=.34pt] (254.7820,146.4000) -- (254.7820,153.6000);
\draw[teal,line width=.34pt] (255.0655,146.4000) -- (255.0655,153.6000);
\draw[teal,line width=.34pt] (255.3490,146.4000) -- (255.3490,153.6000);
\draw[teal,line width=.34pt] (255.6325,146.4000) -- (255.6325,153.6000);
\draw[teal,line width=.34pt] (255.9159,146.4000) -- (255.9159,153.6000);
\draw[teal,line width=.34pt] (256.1994,146.4000) -- (256.1994,153.6000);
\draw[teal,line width=.34pt] (256.4829,146.4000) -- (256.4829,153.6000);
\draw[teal,line width=.34pt] (256.7664,146.4000) -- (256.7664,153.6000);
\draw[teal,line width=.34pt] (257.0499,146.4000) -- (257.0499,153.6000);
\draw[teal,line width=.34pt] (257.6168,146.4000) -- (257.6168,153.6000);
\draw[teal,line width=.34pt] (258.7507,146.4000) -- (258.7507,153.6000);
\draw[teal,line width=.34pt] (259.6012,146.4000) -- (259.6012,153.6000);
\draw[teal,line width=.34pt] (259.8847,146.4000) -- (259.8847,153.6000);
\draw[teal,line width=.34pt] (260.4516,146.4000) -- (260.4516,153.6000);
\draw[teal,line width=.34pt] (260.7351,146.4000) -- (260.7351,153.6000);
\draw[teal,line width=.34pt] (261.3021,146.4000) -- (261.3021,153.6000);
\draw[teal,line width=.34pt] (261.5855,146.4000) -- (261.5855,153.6000);
\draw[teal,line width=.34pt] (262.1525,146.4000) -- (262.1525,153.6000);
\draw[teal,line width=.34pt] (262.4360,146.4000) -- (262.4360,153.6000);
\draw[teal,line width=.34pt] (263.0029,146.4000) -- (263.0029,153.6000);
\draw[teal,line width=.34pt] (263.2864,146.4000) -- (263.2864,153.6000);
\draw[teal,line width=.34pt] (263.8534,146.4000) -- (263.8534,153.6000);
\draw[teal,line width=.34pt] (264.1369,146.4000) -- (264.1369,153.6000);
\draw[teal,line width=.34pt] (264.7038,146.4000) -- (264.7038,153.6000);
\draw[teal,line width=.34pt] (264.9873,146.4000) -- (264.9873,153.6000);
\draw[teal,line width=.34pt] (265.5543,146.4000) -- (265.5543,153.6000);
\draw[teal,line width=.34pt] (265.8377,146.4000) -- (265.8377,153.6000);
\draw[teal,line width=.34pt] (266.4047,146.4000) -- (266.4047,153.6000);
\draw[teal,line width=.34pt] (266.6882,146.4000) -- (266.6882,153.6000);
\draw[teal,line width=.34pt] (267.2551,146.4000) -- (267.2551,153.6000);
\draw[teal,line width=.34pt] (267.5386,146.4000) -- (267.5386,153.6000);
\draw[teal,line width=.34pt] (268.1056,146.4000) -- (268.1056,153.6000);
\draw[teal,line width=.34pt] (268.3891,146.4000) -- (268.3891,153.6000);
\draw[teal,line width=.34pt] (269.2395,146.4000) -- (269.2395,153.6000);
\draw[teal,line width=.34pt] (269.5230,146.4000) -- (269.5230,153.6000);
\draw[teal,line width=.34pt] (270.0899,146.4000) -- (270.0899,153.6000);
\draw[teal,line width=.34pt] (270.3734,146.4000) -- (270.3734,153.6000);
\draw[teal,line width=.34pt] (270.9404,146.4000) -- (270.9404,153.6000);
\draw[teal,line width=.34pt] (271.2239,146.4000) -- (271.2239,153.6000);
\draw[teal,line width=.34pt] (271.7908,146.4000) -- (271.7908,153.6000);
\draw[teal,line width=.34pt] (272.0743,146.4000) -- (272.0743,153.6000);
\draw[teal,line width=.34pt] (272.6413,146.4000) -- (272.6413,153.6000);
\draw[teal,line width=.34pt] (272.9247,146.4000) -- (272.9247,153.6000);
\draw[teal,line width=.34pt] (273.4917,146.4000) -- (273.4917,153.6000);
\draw[teal,line width=.34pt] (273.7752,146.4000) -- (273.7752,153.6000);
\draw[teal,line width=.34pt] (274.3421,146.4000) -- (274.3421,153.6000);
\draw[teal,line width=.34pt] (274.6256,146.4000) -- (274.6256,153.6000);
\draw[teal,line width=.34pt] (275.1926,146.4000) -- (275.1926,153.6000);
\draw[teal,line width=.34pt] (275.4761,146.4000) -- (275.4761,153.6000);
\draw[teal,line width=.34pt] (276.0430,146.4000) -- (276.0430,153.6000);
\draw[teal,line width=.34pt] (276.3265,146.4000) -- (276.3265,153.6000);
\draw[teal,line width=.34pt] (276.8935,146.4000) -- (276.8935,153.6000);
\draw[teal,line width=.34pt] (277.1769,146.4000) -- (277.1769,153.6000);
\draw[teal,line width=.34pt] (277.7439,146.4000) -- (277.7439,153.6000);
\draw[teal,line width=.34pt] (278.0274,146.4000) -- (278.0274,153.6000);
\draw[teal,line width=.34pt] (278.5943,146.4000) -- (278.5943,153.6000);
\draw[teal,line width=.34pt] (278.8778,146.4000) -- (278.8778,153.6000);
\draw[teal,line width=.34pt] (279.4448,146.4000) -- (279.4448,153.6000);
\draw[teal,line width=.34pt] (279.7283,146.4000) -- (279.7283,153.6000);
\draw[teal,line width=.34pt] (280.0117,146.4000) -- (280.0117,153.6000);
\draw[teal,line width=.34pt] (280.5787,146.4000) -- (280.5787,153.6000);
\draw[teal,line width=.34pt] (280.8622,146.4000) -- (280.8622,153.6000);
\draw[teal,line width=.34pt] (281.1457,146.4000) -- (281.1457,153.6000);
\draw[teal,line width=.34pt] (281.4291,146.4000) -- (281.4291,153.6000);
\draw[teal,line width=.34pt] (281.7126,146.4000) -- (281.7126,153.6000);
\draw[teal,line width=.34pt] (281.9961,146.4000) -- (281.9961,153.6000);
\draw[teal,line width=.34pt] (282.2796,146.4000) -- (282.2796,153.6000);
\draw[teal,line width=.34pt] (282.5630,146.4000) -- (282.5630,153.6000);
\draw[teal,line width=.34pt] (282.8465,146.4000) -- (282.8465,153.6000);
\draw[teal,line width=.34pt] (283.1300,146.4000) -- (283.1300,153.6000);
\draw[teal,line width=.34pt] (283.4135,146.4000) -- (283.4135,153.6000);
\draw[teal,line width=.34pt] (283.9804,146.4000) -- (283.9804,153.6000);
\draw[teal,line width=.34pt] (284.2639,146.4000) -- (284.2639,153.6000);
\draw[teal,line width=.34pt] (284.8309,146.4000) -- (284.8309,153.6000);
\draw[teal,line width=.34pt] (285.1144,146.4000) -- (285.1144,153.6000);
\draw[teal,line width=.34pt] (285.3978,146.4000) -- (285.3978,153.6000);
\draw[teal,line width=.34pt] (285.6813,146.4000) -- (285.6813,153.6000);
\draw[teal,line width=.34pt] (285.9648,146.4000) -- (285.9648,153.6000);
\draw[teal,line width=.34pt] (286.2483,146.4000) -- (286.2483,153.6000);
\draw[teal,line width=.34pt] (286.5318,146.4000) -- (286.5318,153.6000);
\draw[teal,line width=.34pt] (286.8152,146.4000) -- (286.8152,153.6000);
\draw[teal,line width=.34pt] (287.0987,146.4000) -- (287.0987,153.6000);
\draw[teal,line width=.34pt] (287.3822,146.4000) -- (287.3822,153.6000);
\draw[teal,line width=.34pt] (287.6657,146.4000) -- (287.6657,153.6000);
\draw[teal,line width=.34pt] (288.2326,146.4000) -- (288.2326,153.6000);
\draw[teal,line width=.34pt] (288.5161,146.4000) -- (288.5161,153.6000);
\draw[teal,line width=.34pt] (288.7996,146.4000) -- (288.7996,153.6000);
\draw[teal,line width=.34pt] (289.3666,146.4000) -- (289.3666,153.6000);
\draw[teal,line width=.34pt] (289.6500,146.4000) -- (289.6500,153.6000);
\draw[teal,line width=.34pt] (289.9335,146.4000) -- (289.9335,153.6000);
\draw[teal,line width=.34pt] (290.5005,146.4000) -- (290.5005,153.6000);
\draw[teal,line width=.34pt] (290.7840,146.4000) -- (290.7840,153.6000);
\draw[teal,line width=.34pt] (291.0674,146.4000) -- (291.0674,153.6000);
\draw[teal,line width=.34pt] (291.6344,146.4000) -- (291.6344,153.6000);
\draw[teal,line width=.34pt] (291.9179,146.4000) -- (291.9179,153.6000);
\draw[teal,line width=.34pt] (292.2014,146.4000) -- (292.2014,153.6000);
\draw[teal,line width=.34pt] (292.7683,146.4000) -- (292.7683,153.6000);
\draw[teal,line width=.34pt] (293.0518,146.4000) -- (293.0518,153.6000);
\draw[teal,line width=.34pt] (293.3353,146.4000) -- (293.3353,153.6000);
\draw[teal,line width=.34pt] (293.9022,146.4000) -- (293.9022,153.6000);
\draw[teal,line width=.34pt] (294.1857,146.4000) -- (294.1857,153.6000);
\draw[teal,line width=.34pt] (294.4692,146.4000) -- (294.4692,153.6000);
\draw[teal,line width=.34pt] (294.7527,146.4000) -- (294.7527,153.6000);
\draw[teal,line width=.34pt] (295.0362,146.4000) -- (295.0362,153.6000);
\draw[teal,line width=.34pt] (295.3196,146.4000) -- (295.3196,153.6000);
\draw[teal,line width=.34pt] (295.6031,146.4000) -- (295.6031,153.6000);
\draw[teal,line width=.34pt] (295.8866,146.4000) -- (295.8866,153.6000);
\draw[teal,line width=.34pt] (296.1701,146.4000) -- (296.1701,153.6000);
\draw[teal,line width=.34pt] (296.4536,146.4000) -- (296.4536,153.6000);
\draw[teal,line width=.34pt] (296.7370,146.4000) -- (296.7370,153.6000);
\draw[teal,line width=.34pt] (297.3040,146.4000) -- (297.3040,153.6000);
\draw[teal,line width=.34pt] (297.5875,146.4000) -- (297.5875,153.6000);
\draw[teal,line width=.34pt] (298.1544,146.4000) -- (298.1544,153.6000);
\draw[teal,line width=.34pt] (298.4379,146.4000) -- (298.4379,153.6000);
\draw[teal,line width=.34pt] (298.7214,146.4000) -- (298.7214,153.6000);
\draw[teal,line width=.34pt] (299.0049,146.4000) -- (299.0049,153.6000);
\draw[teal,line width=.34pt] (299.2884,146.4000) -- (299.2884,153.6000);
\draw[teal,line width=.34pt] (299.5718,146.4000) -- (299.5718,153.6000);
\draw[teal,line width=.34pt] (299.8553,146.4000) -- (299.8553,153.6000);
\draw[teal,line width=.34pt] (300.1388,146.4000) -- (300.1388,153.6000);
\draw[teal,line width=.34pt] (300.4223,146.4000) -- (300.4223,153.6000);
\draw[teal,line width=.34pt] (300.7058,146.4000) -- (300.7058,153.6000);
\draw[teal,line width=.34pt] (300.9892,146.4000) -- (300.9892,153.6000);
\draw[teal,line width=.34pt] (301.5562,146.4000) -- (301.5562,153.6000);
\draw[teal,line width=.34pt] (301.8397,146.4000) -- (301.8397,153.6000);
\draw[teal,line width=.34pt] (302.1232,146.4000) -- (302.1232,153.6000);
\draw[teal,line width=.34pt] (302.6901,146.4000) -- (302.6901,153.6000);
\draw[teal,line width=.34pt] (302.9736,146.4000) -- (302.9736,153.6000);
\draw[teal,line width=.34pt] (303.5406,146.4000) -- (303.5406,153.6000);
\draw[teal,line width=.34pt] (303.8240,146.4000) -- (303.8240,153.6000);
\draw[teal,line width=.34pt] (304.3910,146.4000) -- (304.3910,153.6000);
\draw[teal,line width=.34pt] (304.6745,146.4000) -- (304.6745,153.6000);
\draw[teal,line width=.34pt] (305.2414,146.4000) -- (305.2414,153.6000);
\draw[teal,line width=.34pt] (305.5249,146.4000) -- (305.5249,153.6000);
\draw[teal,line width=.34pt] (306.0919,146.4000) -- (306.0919,153.6000);
\draw[teal,line width=.34pt] (306.3754,146.4000) -- (306.3754,153.6000);
\draw[teal,line width=.34pt] (306.9423,146.4000) -- (306.9423,153.6000);
\draw[teal,line width=.34pt] (307.2258,146.4000) -- (307.2258,153.6000);
\draw[teal,line width=.34pt] (307.7928,146.4000) -- (307.7928,153.6000);
\draw[teal,line width=.34pt] (308.0762,146.4000) -- (308.0762,153.6000);
\draw[teal,line width=.34pt] (308.6432,146.4000) -- (308.6432,153.6000);
\draw[teal,line width=.34pt] (308.9267,146.4000) -- (308.9267,153.6000);
\draw[teal,line width=.34pt] (309.7771,146.4000) -- (309.7771,153.6000);
\draw[teal,line width=.34pt] (310.0606,146.4000) -- (310.0606,153.6000);
\draw[teal,line width=.34pt] (310.3441,146.4000) -- (310.3441,153.6000);
\draw[teal,line width=.34pt] (310.9110,146.4000) -- (310.9110,153.6000);
\draw[teal,line width=.34pt] (311.1945,146.4000) -- (311.1945,153.6000);
\draw[teal,line width=.34pt] (311.4780,146.4000) -- (311.4780,153.6000);
\draw[teal,line width=.34pt] (311.7615,146.4000) -- (311.7615,153.6000);
\draw[teal,line width=.34pt] (312.0450,146.4000) -- (312.0450,153.6000);
\draw[teal,line width=.34pt] (312.3284,146.4000) -- (312.3284,153.6000);
\draw[teal,line width=.34pt] (312.8954,146.4000) -- (312.8954,153.6000);
\draw[teal,line width=.34pt] (313.1789,146.4000) -- (313.1789,153.6000);
\draw[teal,line width=.34pt] (314.3128,146.4000) -- (314.3128,153.6000);
\draw[teal,line width=.34pt] (314.8798,146.4000) -- (314.8798,153.6000);
\draw[teal,line width=.34pt] (315.1632,146.4000) -- (315.1632,153.6000);
\draw[teal,line width=.34pt] (315.4467,146.4000) -- (315.4467,153.6000);
\draw[teal,line width=.34pt] (315.7302,146.4000) -- (315.7302,153.6000);
\draw[teal,line width=.34pt] (316.0137,146.4000) -- (316.0137,153.6000);
\draw[teal,line width=.34pt] (316.2972,146.4000) -- (316.2972,153.6000);
\draw[teal,line width=.34pt] (316.5806,146.4000) -- (316.5806,153.6000);
\draw[teal,line width=.34pt] (316.8641,146.4000) -- (316.8641,153.6000);
\draw[teal,line width=.34pt] (317.1476,146.4000) -- (317.1476,153.6000);
\draw[teal,line width=.34pt] (317.7146,146.4000) -- (317.7146,153.6000);
\draw[teal,line width=.34pt] (318.8485,146.4000) -- (318.8485,153.6000);
\draw[teal,line width=.34pt] (319.1320,146.4000) -- (319.1320,153.6000);
\draw[teal,line width=.34pt] (319.6989,146.4000) -- (319.6989,153.6000);
\draw[teal,line width=.34pt] (319.9824,146.4000) -- (319.9824,153.6000);
\draw[teal,line width=.34pt] (320.2659,146.4000) -- (320.2659,153.6000);
\draw[teal,line width=.34pt] (320.5494,146.4000) -- (320.5494,153.6000);
\draw[teal,line width=.34pt] (320.8328,146.4000) -- (320.8328,153.6000);
\draw[teal,line width=.34pt] (321.1163,146.4000) -- (321.1163,153.6000);
\draw[teal,line width=.34pt] (321.6833,146.4000) -- (321.6833,153.6000);
\draw[teal,line width=.34pt] (321.9668,146.4000) -- (321.9668,153.6000);
\draw[teal,line width=.34pt] (322.2502,146.4000) -- (322.2502,153.6000);
\draw[teal,line width=.34pt] (323.1007,146.4000) -- (323.1007,153.6000);
\draw[teal,line width=.34pt] (323.3842,146.4000) -- (323.3842,153.6000);
\draw[teal,line width=.34pt] (323.9511,146.4000) -- (323.9511,153.6000);
\draw[teal,line width=.34pt] (324.2346,146.4000) -- (324.2346,153.6000);
\draw[teal,line width=.34pt] (324.8016,146.4000) -- (324.8016,153.6000);
\draw[teal,line width=.34pt] (325.0850,146.4000) -- (325.0850,153.6000);
\draw[teal,line width=.34pt] (325.9355,146.4000) -- (325.9355,153.6000);
\draw[teal,line width=.34pt] (326.5024,146.4000) -- (326.5024,153.6000);
\draw[teal,line width=.34pt] (327.3529,146.4000) -- (327.3529,153.6000);
\draw[teal,line width=.34pt] (327.6364,146.4000) -- (327.6364,153.6000);
\draw[teal,line width=.34pt] (328.2033,146.4000) -- (328.2033,153.6000);
\draw[teal,line width=.34pt] (328.4868,146.4000) -- (328.4868,153.6000);
\draw[teal,line width=.34pt] (329.3372,146.4000) -- (329.3372,153.6000);
\draw[teal,line width=.34pt] (330.4712,146.4000) -- (330.4712,153.6000);
\draw[teal,line width=.34pt] (331.0381,146.4000) -- (331.0381,153.6000);
\draw[teal,line width=.34pt] (331.3216,146.4000) -- (331.3216,153.6000);
\draw[teal,line width=.34pt] (331.6051,146.4000) -- (331.6051,153.6000);
\draw[teal,line width=.34pt] (331.8886,146.4000) -- (331.8886,153.6000);
\draw[teal,line width=.34pt] (332.1720,146.4000) -- (332.1720,153.6000);
\draw[teal,line width=.34pt] (332.4555,146.4000) -- (332.4555,153.6000);
\draw[teal,line width=.34pt] (332.7390,146.4000) -- (332.7390,153.6000);
\draw[teal,line width=.34pt] (333.0225,146.4000) -- (333.0225,153.6000);
\draw[teal,line width=.34pt] (333.3060,146.4000) -- (333.3060,153.6000);
\draw[teal,line width=.34pt] (333.8729,146.4000) -- (333.8729,153.6000);
\draw[teal,line width=.34pt] (334.7234,146.4000) -- (334.7234,153.6000);
\draw[teal,line width=.34pt] (335.2903,146.4000) -- (335.2903,153.6000);
\draw[teal,line width=.34pt] (335.5738,146.4000) -- (335.5738,153.6000);
\draw[teal,line width=.34pt] (335.8573,146.4000) -- (335.8573,153.6000);
\draw[teal,line width=.34pt] (336.1408,146.4000) -- (336.1408,153.6000);
\draw[teal,line width=.34pt] (336.4242,146.4000) -- (336.4242,153.6000);
\draw[teal,line width=.34pt] (336.7077,146.4000) -- (336.7077,153.6000);
\draw[teal,line width=.34pt] (336.9912,146.4000) -- (336.9912,153.6000);
\draw[teal,line width=.34pt] (337.2747,146.4000) -- (337.2747,153.6000);
\draw[teal,line width=.34pt] (337.5582,146.4000) -- (337.5582,153.6000);
\draw[teal,line width=.34pt] (338.1251,146.4000) -- (338.1251,153.6000);
\draw[teal,line width=.34pt] (339.2590,146.4000) -- (339.2590,153.6000);
\draw[teal,line width=.34pt] (340.1095,146.4000) -- (340.1095,153.6000);
\draw[teal,line width=.34pt] (340.3930,146.4000) -- (340.3930,153.6000);
\draw[teal,line width=.34pt] (340.9599,146.4000) -- (340.9599,153.6000);
\draw[teal,line width=.34pt] (341.2434,146.4000) -- (341.2434,153.6000);
\draw[teal,line width=.34pt] (342.0938,146.4000) -- (342.0938,153.6000);
\draw[teal,line width=.34pt] (342.6608,146.4000) -- (342.6608,153.6000);
\draw[teal,line width=.34pt] (343.5112,146.4000) -- (343.5112,153.6000);
\draw[teal,line width=.34pt] (343.7947,146.4000) -- (343.7947,153.6000);
\draw[teal,line width=.34pt] (344.3617,146.4000) -- (344.3617,153.6000);
\draw[teal,line width=.34pt] (344.6452,146.4000) -- (344.6452,153.6000);
\draw[teal,line width=.34pt] (345.2121,146.4000) -- (345.2121,153.6000);
\draw[teal,line width=.34pt] (345.4956,146.4000) -- (345.4956,153.6000);
\draw[teal,line width=.34pt] (346.3460,146.4000) -- (346.3460,153.6000);
\draw[teal,line width=.34pt] (346.9130,146.4000) -- (346.9130,153.6000);
\draw[teal,line width=.34pt] (347.7634,146.4000) -- (347.7634,153.6000);
\draw[teal,line width=.34pt] (348.0469,146.4000) -- (348.0469,153.6000);
\draw[teal,line width=.34pt] (348.6139,146.4000) -- (348.6139,153.6000);
\draw[teal,line width=.34pt] (348.8974,146.4000) -- (348.8974,153.6000);
\draw[teal,line width=.34pt] (349.4643,146.4000) -- (349.4643,153.6000);
\draw[teal,line width=.34pt] (349.7478,146.4000) -- (349.7478,153.6000);
\draw[teal,line width=.34pt] (350.3148,146.4000) -- (350.3148,153.6000);
\draw[teal,line width=.34pt] (350.5982,146.4000) -- (350.5982,153.6000);
\draw[teal,line width=.34pt] (351.1652,146.4000) -- (351.1652,153.6000);
\draw[teal,line width=.34pt] (351.4487,146.4000) -- (351.4487,153.6000);
\draw[teal,line width=.34pt] (352.2991,146.4000) -- (352.2991,153.6000);
\draw[teal,line width=.34pt] (352.5826,146.4000) -- (352.5826,153.6000);
\draw[teal,line width=.34pt] (353.1496,146.4000) -- (353.1496,153.6000);
\draw[teal,line width=.34pt] (353.4330,146.4000) -- (353.4330,153.6000);
\draw[teal,line width=.34pt] (353.7165,146.4000) -- (353.7165,153.6000);
\node[] at (401.000,150.000){572};
\node[anchor=east] at (56.000,136.000){$p=1013$};
\path[fill=back] (64.0000,132.2000) rectangle (354.0000,139.8000);
\draw[teal,line width=.34pt] (68.8192,132.4000) -- (68.8192,139.6000);
\draw[teal,line width=.34pt] (85.5445,132.4000) -- (85.5445,139.6000);
\draw[teal,line width=.34pt] (85.8280,132.4000) -- (85.8280,139.6000);
\draw[teal,line width=.34pt] (86.1114,132.4000) -- (86.1114,139.6000);
\draw[teal,line width=.34pt] (90.0802,132.4000) -- (90.0802,139.6000);
\draw[teal,line width=.34pt] (90.3636,132.4000) -- (90.3636,139.6000);
\draw[teal,line width=.34pt] (90.6471,132.4000) -- (90.6471,139.6000);
\draw[teal,line width=.34pt] (153.0127,132.4000) -- (153.0127,139.6000);
\draw[teal,line width=.34pt] (153.5797,132.4000) -- (153.5797,139.6000);
\draw[teal,line width=.34pt] (157.8319,132.4000) -- (157.8319,139.6000);
\draw[teal,line width=.34pt] (158.1153,132.4000) -- (158.1153,139.6000);
\draw[teal,line width=.34pt] (174.8407,132.4000) -- (174.8407,139.6000);
\draw[teal,line width=.34pt] (175.1241,132.4000) -- (175.1241,139.6000);
\draw[teal,line width=.34pt] (175.4076,132.4000) -- (175.4076,139.6000);
\draw[teal,line width=.34pt] (179.3763,132.4000) -- (179.3763,139.6000);
\draw[teal,line width=.34pt] (179.6598,132.4000) -- (179.6598,139.6000);
\draw[teal,line width=.34pt] (179.9433,132.4000) -- (179.9433,139.6000);
\draw[teal,line width=.34pt] (245.9941,132.4000) -- (245.9941,139.6000);
\draw[teal,line width=.34pt] (250.5298,132.4000) -- (250.5298,139.6000);
\draw[teal,line width=.34pt] (250.8133,132.4000) -- (250.8133,139.6000);
\draw[teal,line width=.34pt] (267.5386,132.4000) -- (267.5386,139.6000);
\draw[teal,line width=.34pt] (268.1056,132.4000) -- (268.1056,139.6000);
\draw[teal,line width=.34pt] (272.0743,132.4000) -- (272.0743,139.6000);
\draw[teal,line width=.34pt] (272.6413,132.4000) -- (272.6413,139.6000);
\draw[teal,line width=.34pt] (335.2903,132.4000) -- (335.2903,139.6000);
\draw[teal,line width=.34pt] (335.5738,132.4000) -- (335.5738,139.6000);
\draw[teal,line width=.34pt] (340.1095,132.4000) -- (340.1095,139.6000);
\draw[teal,line width=.34pt] (346.3460,132.4000) -- (346.3460,139.6000);
\draw[teal,line width=.34pt] (350.5982,132.4000) -- (350.5982,139.6000);
\draw[teal,line width=.34pt] (351.1652,132.4000) -- (351.1652,139.6000);
\node[] at (401.000,136.000){30};
\node[anchor=east] at (56.000,122.000){$p=1019$};
\path[fill=back] (64.0000,118.2000) rectangle (354.0000,125.8000);
\draw[teal,line width=.34pt] (340.1095,118.4000) -- (340.1095,125.6000);
\node[] at (401.000,122.000){1};
\node[anchor=east] at (56.000,108.000){$p=1021$};
\path[fill=back] (64.0000,104.2000) rectangle (354.0000,111.8000);
\node[] at (401.000,108.000){0};
\draw[ink!60] (64.0000,102.0000) -- (64.0000,100.0000);
\node[font=\sffamily\scriptsize] at (64.000,94.000){1};
\draw[ink!60] (136.2874,102.0000) -- (136.2874,100.0000);
\node[font=\sffamily\scriptsize] at (136.287,94.000){256};
\draw[ink!60] (208.8583,102.0000) -- (208.8583,100.0000);
\node[font=\sffamily\scriptsize] at (208.858,94.000){512};
\draw[ink!60] (281.4291,102.0000) -- (281.4291,100.0000);
\node[font=\sffamily\scriptsize] at (281.429,94.000){768};
\draw[ink!60] (354.0000,102.0000) -- (354.0000,100.0000);
\node[font=\sffamily\scriptsize] at (354.000,94.000){1024};
\node[anchor=west,font=\sffamily\bfseries\footnotesize] at (0.000,69.000){12-site seed};
\node[anchor=center] at (235.000,69.000){Degree of a possible rational factor};
\node[font=\sffamily\bfseries\footnotesize] at (401.000,69.000){Count};
\node[anchor=east] at (56.000,53.000){$p=1009$};
\path[fill=back] (64.0000,49.2000) rectangle (354.0000,56.8000);
\draw[teal,line width=.34pt] (64.4250,49.4000) -- (64.4250,56.6000);
\draw[teal,line width=.34pt] (76.4670,49.4000) -- (76.4670,56.6000);
\draw[teal,line width=.34pt] (77.0337,49.4000) -- (77.0337,56.6000);
\draw[teal,line width=.34pt] (79.8671,49.4000) -- (79.8671,56.6000);
\draw[teal,line width=.34pt] (80.4338,49.4000) -- (80.4338,56.6000);
\draw[teal,line width=.34pt] (92.4758,49.4000) -- (92.4758,56.6000);
\draw[teal,line width=.34pt] (93.0425,49.4000) -- (93.0425,56.6000);
\draw[teal,line width=.34pt] (162.4612,49.4000) -- (162.4612,56.6000);
\draw[teal,line width=.34pt] (163.0278,49.4000) -- (163.0278,56.6000);
\draw[teal,line width=.34pt] (175.0699,49.4000) -- (175.0699,56.6000);
\draw[teal,line width=.34pt] (175.6365,49.4000) -- (175.6365,56.6000);
\draw[teal,line width=.34pt] (178.4700,49.4000) -- (178.4700,56.6000);
\draw[teal,line width=.34pt] (179.0366,49.4000) -- (179.0366,56.6000);
\draw[teal,line width=.34pt] (191.0787,49.4000) -- (191.0787,56.6000);
\draw[teal,line width=.34pt] (191.6453,49.4000) -- (191.6453,56.6000);
\draw[teal,line width=.34pt] (278.7728,49.4000) -- (278.7728,56.6000);
\draw[teal,line width=.34pt] (279.3395,49.4000) -- (279.3395,56.6000);
\draw[teal,line width=.34pt] (291.3815,49.4000) -- (291.3815,56.6000);
\draw[teal,line width=.34pt] (291.9482,49.4000) -- (291.9482,56.6000);
\draw[teal,line width=.34pt] (294.7816,49.4000) -- (294.7816,56.6000);
\draw[teal,line width=.34pt] (295.3483,49.4000) -- (295.3483,56.6000);
\draw[teal,line width=.34pt] (301.4402,49.4000) -- (301.4402,56.6000);
\draw[teal,line width=.34pt] (302.0068,49.4000) -- (302.0068,56.6000);
\draw[teal,line width=.34pt] (307.3903,49.4000) -- (307.3903,56.6000);
\draw[teal,line width=.34pt] (307.9570,49.4000) -- (307.9570,56.6000);
\draw[teal,line width=.34pt] (314.0489,49.4000) -- (314.0489,56.6000);
\draw[teal,line width=.34pt] (314.6155,49.4000) -- (314.6155,56.6000);
\draw[teal,line width=.34pt] (317.4489,49.4000) -- (317.4489,56.6000);
\draw[teal,line width=.34pt] (318.0156,49.4000) -- (318.0156,56.6000);
\draw[teal,line width=.34pt] (330.0576,49.4000) -- (330.0576,56.6000);
\draw[teal,line width=.34pt] (330.6243,49.4000) -- (330.6243,56.6000);
\node[] at (401.000,53.000){31};
\node[anchor=east] at (56.000,39.000){$p=1013$};
\path[fill=back] (64.0000,35.2000) rectangle (354.0000,42.8000);
\draw[teal,line width=.34pt] (76.4670,35.4000) -- (76.4670,42.6000);
\draw[teal,line width=.34pt] (77.0337,35.4000) -- (77.0337,42.6000);
\draw[teal,line width=.34pt] (79.8671,35.4000) -- (79.8671,42.6000);
\draw[teal,line width=.34pt] (92.4758,35.4000) -- (92.4758,42.6000);
\draw[teal,line width=.34pt] (93.0425,35.4000) -- (93.0425,42.6000);
\draw[teal,line width=.34pt] (175.0699,35.4000) -- (175.0699,42.6000);
\draw[teal,line width=.34pt] (178.4700,35.4000) -- (178.4700,42.6000);
\draw[teal,line width=.34pt] (191.0787,35.4000) -- (191.0787,42.6000);
\node[] at (401.000,39.000){8};
\node[anchor=east] at (56.000,25.000){$p=1019$};
\path[fill=back] (64.0000,21.2000) rectangle (354.0000,28.8000);
\node[] at (401.000,25.000){0};
\draw[ink!60] (64.0000,19.0000) -- (64.0000,17.0000);
\node[font=\sffamily\scriptsize] at (64.000,11.000){1};
\draw[ink!60] (136.3937,19.0000) -- (136.3937,17.0000);
\node[font=\sffamily\scriptsize] at (136.394,11.000){512};
\draw[ink!60] (208.9292,19.0000) -- (208.9292,17.0000);
\node[font=\sffamily\scriptsize] at (208.929,11.000){1024};
\draw[ink!60] (281.4646,19.0000) -- (281.4646,17.0000);
\node[font=\sffamily\scriptsize] at (281.465,11.000){1536};
\draw[ink!60] (354.0000,19.0000) -- (354.0000,17.0000);
\node[font=\sffamily\scriptsize] at (354.000,11.000){2048};
\end{tikzpicture}

%% file: figures/escape.tex
\begin{tikzpicture}[x=1pt,y=1pt,inner sep=0pt,outer sep=0pt,font=\sffamily\footnotesize,text=ink]
\node[anchor=west,font=\sffamily\bfseries\footnotesize] at (8.000,83.000){Block $A$};
\node[anchor=east,font=\sffamily\bfseries\footnotesize] at (398.000,83.000){Block $B$};
\path[rounded corners=1.3pt,fill=back] (141.0000,75.0000) rectangle (223.0000,92.0000);
\path[rounded corners=1.3pt,fill=back] (242.0000,75.0000) rectangle (324.0000,92.0000);
\draw[ink,line width=.7pt] (92.0000,83.0000) -- (212.0000,83.0000);
\draw[ink,line width=.7pt] (253.0000,83.0000) -- (340.0000,83.0000);
\draw[rust,dashed,line width=1.25pt] (212.0000,83.0000) -- (253.0000,83.0000);
\path[fill=ink] (122.0000,83.0000) circle[radius=3.3pt];
\path[fill=ink] (152.0000,83.0000) circle[radius=3.3pt];
\path[fill=ink] (182.0000,83.0000) circle[radius=3.3pt];
\path[fill=ink] (212.0000,83.0000) circle[radius=3.3pt];
\path[fill=ink] (253.0000,83.0000) circle[radius=3.3pt];
\path[fill=ink] (283.0000,83.0000) circle[radius=3.3pt];
\path[fill=ink] (313.0000,83.0000) circle[radius=3.3pt];
\path[draw=rust,line width=.95pt] (122.0000,83.0000) circle[radius=6.2pt];
\node[text=rust] at (232.500,97.000){weak link};
\node[] at (182.000,97.000){collar $A$};
\node[] at (283.000,97.000){collar $B$};
\node[fill=white] at (92.000,83.000){$\cdots$};
\node[fill=white] at (340.000,83.000){$\cdots$};
\node[anchor=west,font=\sffamily\bfseries\footnotesize] at (8.000,60.000){Depth};
\node[font=\sffamily\bfseries\footnotesize] at (122.000,60.000){$A_{4}$};
\node[font=\sffamily\bfseries\footnotesize] at (152.000,60.000){$A_{3}$};
\node[font=\sffamily\bfseries\footnotesize] at (182.000,60.000){$A_{2}$};
\node[font=\sffamily\bfseries\footnotesize] at (212.000,60.000){$A_{1}$};
\node[font=\sffamily\bfseries\footnotesize] at (304.000,60.000){11-site coeff.};
\node[font=\sffamily\bfseries\footnotesize] at (379.000,60.000){12-site coeff.};
\draw[ink!45] (8.0000,52.0000) -- (406.0000,52.0000);
\node[] at (24.000,44.000){0};
\node[text=ink!46] at (122.000,44.000){$I$};
\node[text=ink!46] at (152.000,44.000){$I$};
\node[text=ink!46] at (182.000,44.000){$I$};
\node[text=ink] at (212.000,44.000){$X$};
\node[] at (304.000,44.000){$1$};
\node[] at (379.000,44.000){$1$};
\node[] at (24.000,31.000){1};
\node[text=ink!46] at (122.000,31.000){$I$};
\node[text=ink!46] at (152.000,31.000){$I$};
\node[text=ink] at (182.000,31.000){$Z$};
\node[text=ink] at (212.000,31.000){$XZ$};
\node[] at (304.000,31.000){$10$};
\node[] at (379.000,31.000){$6$};
\node[] at (24.000,18.000){2};
\node[text=ink!46] at (122.000,18.000){$I$};
\node[text=ink] at (152.000,18.000){$Z$};
\node[text=ink] at (182.000,18.000){$Z$};
\node[text=ink] at (212.000,18.000){$Z$};
\node[] at (304.000,18.000){$128$};
\node[] at (379.000,18.000){$96$};
\node[] at (24.000,5.000){3};
\node[text=rust] at (122.000,5.000){$Z$};
\node[text=ink] at (152.000,5.000){$Z$};
\node[text=ink] at (182.000,5.000){$Z$};
\node[text=ink] at (212.000,5.000){$XZ$};
\node[] at (304.000,5.000){$-480$};
\node[] at (379.000,5.000){$1440$};
\end{tikzpicture}